\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,enumitem,tabularx}
\usepackage{microtype,xcolor,fancyhdr,titlesec,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{153449}
\definecolor{sea}{HTML}{00665E}
\definecolor{accent}{HTML}{9B481F}
\definecolor{rulecolor}{HTML}{B9C9CD}
\definecolor{wash}{HTML}{F0F6F5}
\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=true,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
  pdfauthor={Kazuki Matoya},
  pdftitle={A Deterministic Polynomial-Time Algorithm for Edmonds’ Problem with Bounded Coefficient Rank},
  pdfsubject={Edmonds’ problem, commutative rank and polynomial identity testing}}
\titlespacing*{\paragraph}{0pt}{7pt plus 2pt minus 1pt}{.65em}
\setlist{nosep,leftmargin=*,topsep=4pt,itemsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\crk}{\operatorname{crk}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\size}{\operatorname{size}}
\newcommand{\score}{\operatorname{score}}
\newcommand{\vecc}{\operatorname{vec}}

\newcommand{\lean}[1]{{\small\ttfamily #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon \texttt{#1}}}
\newcommand{\algname}[1]{\textsc{#1}}
\newcommand{\qheading}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\centermoves}[3]{%
\begin{center}
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,every node/.style={font=\small}]
\node[inner sep=0pt] (a) at (0,0) {$(0,0,0)$};
\node[inner sep=0pt] (b) at (5.5,0) {$(0,1,0)$};
\node[inner sep=0pt] (c) at (11,0) {$(1,1,1)$};
\draw[->,thick,sea] ([xshift=3mm]a.east) -- node[above=2pt] {$x_2\gets1$} ([xshift=-3mm]b.west);
\draw[->,thick,accent] ([xshift=3mm]b.east) -- node[above=2pt] {$x_1,x_3\gets1$} ([xshift=-3mm]c.west);
\node[below=4pt,ink] at (a.south) {#1};
\node[below=4pt,sea] at (b.south) {#2};
\node[below=4pt,accent] at (c.south) {#3};
\end{tikzpicture}
\end{center}}

\newcommand{\MSTitle}{A Deterministic Polynomial-Time Algorithm for Edmonds' Problem with Bounded Coefficient Rank}
\newcommand{\MSPaperTitle}{A Deterministic Polynomial-Time Algorithm for Edmonds' Problem with Bounded Coefficient Rank}
\newcommand{\MSDisplayTitle}{A Deterministic Polynomial-Time Algorithm for\\Edmonds' Problem with Bounded Coefficient Rank}
\newcommand{\MSShortTitle}{Edmonds' Problem with Bounded Coefficient Rank}
\newcommand{\MSRecord}{Hexagon 2612.09187}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.09187}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.09187v3}{v3}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:lean}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/edmonds-coefficient-rank}
\newcommand{\MSProofID}{a9c74f3ff31b}
\newcommand{\MSDeclaration}{BoundedRank.fixed\_coefficient\_rank}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/edmonds-coefficient-rank/Main.lean\#L59}
\newcommand{\MSTextWidth}{158mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
The commutative rank of a polynomial matrix is the size of its largest square submatrix whose determinant is not identically zero. We compute this rank for rectangular matrices of affine expressions over any field. Suppose the coefficient matrix of each variable has rank at most $d$. Matoya's earlier algorithm (Hexagon 2612.09001) handles $d=2$ and returns a witnessing minor and assignment. For the rank alone, we give a deterministic polynomial-time algorithm for every fixed $d$. The polynomial degree may depend on $d$. The bound excludes preparation of the fixed tests for $d$. A rank increase can require changing every variable. We find a new starting point from which a bounded number of changes suffices to exceed the original rank whenever possible. This bound depends only on $d$. Lean 4 verifies the rank and step bound for the fixed tests.
\end{abstract}
\MSGuide{Read the example in Section~\ref{sec:idea}, the common center theorem in Section~\ref{sec:algorithm} and the dependence on $d$ in Section~\ref{sec:exponent}.}

\section{Edmonds' problem with bounded coefficient rank}\label{sec:result}

In the symbolic rank version of Edmonds' problem~\cite{Edmonds}, the
input consists of explicit matrices $A,B_1,\ldots,B_m\in K^{r\times c}$
over a field $K$. With $x_1,\ldots,x_m$ independent commuting
indeterminates, the task is to compute the \emph{commutative rank}
of the affine pencil
\begin{equation}\label{eq:pencil}
 M(x)=A+\sum_{i=1}^m x_i B_i,\qquad
 \crk M=\rk_{K(x_1,\ldots,x_m)}M(x).
\end{equation}
Equivalently, we seek the largest order of a minor that is a nonzero
polynomial. For a square pencil the decision problem asks whether this
rank equals the order of the matrix. Put $N=r+c+m$.

\begin{theorem}\label{thm:main}
For every fixed $d\in\N$ there are deterministic programs and
polynomials $T_d,P_d$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over any input field $K$, the arithmetic program terminates
within $T_d(N)$ steps. If $\rk_K B_i\le d$ for all $i$, it returns $\crk M$.
\item Over $\Q$, a direct arithmetic program has the same guarantees.
If each input entry has at most $H$ bits in reduced form, the length of
each intermediate scalar is at most $P_d(N+H)$ bits. A program using
binary words for the scalars gives the same answer within $P_d(N+H)$
steps, including padding the input and reducing fractions.
\end{enumerate}
The cost model charges individual field operations, zero tests, basic
index operations, comparisons and single-cell accesses. It retains the
unit costs for indices and array accesses in the binary version.
\end{theorem}

The rank hypothesis guarantees correctness. The time bounds hold on all
inputs and include the preliminary calculations from the dimensions
and, in the binary case, the input word width. The degree of the time
bound may depend on $d$ (Section~\ref{sec:exponent}). Section~\ref{sec:tree}
gives a finite procedure for preparing the test list for each $d$.
The time bound starts with this list fixed and includes the work of
sizing the search for the given dimensions.

\qheading{What the rank bound controls.}
The rank of $A$ and the answer can grow freely. For example,
$\diag(x_1,\ldots,x_m)$ has coefficient ranks one and answer $m$.
Conversely, $\rk B_i\le\crk M$ since the coefficient of $x_i^k$ in
each $k$-minor is the corresponding minor of $B_i$.

The commutative rank can exceed every rank obtained by substitution
in $K$. Over the two-element field, $\diag(x,x-1)$ has commutative
rank two and rank one at both field elements.

\section{Why change the center?}\label{sec:idea}

For $m\ge3$, consider the upper bidiagonal matrix with diagonal
$x_1,\ldots,x_m$ and ones immediately above it. Each $B_i$ has rank
one. The determinant is $x_1\cdots x_m$, while the submatrix in the
first $m-1$ rows and last $m-1$ columns has determinant one. Thus the
rank is $m-1$ as long as any coordinate stays zero. A search that
accepts only strict rank increases must change all $m$ coordinates
in its first move from the origin.

What can we measure while the rank stays fixed? Let $G$ have ones
immediately below the diagonal and zeros elsewhere. Then $AGA=A$
for $A=M(0)$. Put $C=-G$ and $Z=\diag(z_1,\ldots,z_m)$. At a
candidate center $z$ consider
\[
                   C^z=C(I-ZC)^{-1}.
\]
Section~\ref{sec:transfer} will derive this matrix from the rank
test. Here $ZC$ is strictly lower triangular, so the inverse is the
finite sum $\sum_{\ell=0}^{m-1}(ZC)^\ell$. For $i>j$ this gives
\[
                  C^z_{ij}=(-1)^{i-j}\prod_{j<k<i}z_k.
\]
All other entries vanish. Thus $C^z_{j+2,j}$ records the single
coordinate $z_{j+1}$. Figure~\ref{fig:path} illustrates the case $m=4$.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 vertex/.style={circle,inner sep=0pt,minimum size=17pt,draw=ink,fill=white,text=ink}]
\foreach \i in {1,...,4} \node[vertex] (v\i) at ({1.52*(\i-1)},0) {$\i$};
\foreach \i/\j in {1/2,2/3,3/4}
 \draw[->,ink] (v\i) -- node[below=1pt] {$-1$} (v\j);
\draw[->,sea,thick] (v1) to[out=51,in=129] node[above=1pt] {$z_2$} (v3);
\draw[->,sea,thick] (v2) to[out=-51,in=-129] node[below=1pt] {$z_3$} (v4);
\draw[->,accent,thick] (v1) to[out=74,in=106] node[above=1pt] {$-z_2z_3$} (v4);
\end{tikzpicture}
\end{minipage}%
\begin{minipage}[c]{.52\linewidth}
\[
 C^z=\begin{pmatrix}
 0&0&0&0\\
 -1&0&0&0\\
 {\color{sea}z_2}&-1&0&0\\
 {\color{accent}-z_2z_3}&{\color{sea}z_3}&-1&0
 \end{pmatrix}.
\]
\end{minipage}
\caption{The arrow $j\to i$ carries the entry $C^z_{ij}$. A change
at label $2$ or $3$ can create an arrow even while the determinant
stays zero.}\label{fig:path}
\end{figure}

Count the nonzero entries of $C^z$. Setting an internal coordinate
$z_k$ from zero to one makes $C^z_{k+1,k-1}$ nonzero. Every product
that was already nonzero avoids $z_k$, so all such entries survive.
At a local maximum under these moves all internal coordinates must
therefore be nonzero. Starting at zero, we can reach such a center
with the rank still $m-1$. Setting the two endpoints to one together
then raises the rank to $m$.

For general pencils, several products contributing to a single entry
may cancel. We use a finite list of integer polynomials, each evaluated
on the blocks indexed by a short tuple of labels. Each evaluation
gives one \emph{observation}. The algorithm increases the number of
nonzero observations, its \emph{score}, then tests small displacements
from the resulting center. It need never identify which observation
could lead to a rank increase.

\qheading{Two obstacles.}
Suppose we have a point witnessing a nonzero value of some objective
polynomial. To reduce the number of coordinates we change, we first
need a small tuple on which we can omit a coordinate. We recognize such
tuples by comparing two spaces of coefficient vectors. The determinants
certifying this comparison can have higher degree than the original
objective. If we use one as a new objective, how can we avoid having
to handle ever higher degrees? Section~\ref{sec:descent} gives a rule
for changing objectives while reducing the support.
Section~\ref{sec:finite} proves that a finite family of tests suffices
for this rule.

The center depends on the actual coefficients. From this center, the
number of coordinates we need to change in one trial is bounded in
terms of $d$ alone. With a grid of polynomial size in $m$ for each
coordinate, all these trials take polynomial time in $r+c+m$.

\section{Background and scope}\label{sec:background}

\paragraph{Repeated indeterminates.}
With a distinct indeterminate in each permitted position, each
transversal gives a distinct monomial in a minor. Edmonds~\cite[pp.~242,
244]{Edmonds} used this link to systems of distinct representatives
and asked about ranks of polynomial matrices, including linear
matrices with repeated indeterminates. Repetition allows cancellation.
For instance $\left(\begin{smallmatrix}x&y\\x&y\end{smallmatrix}\right)$
has a transversal of size two but its determinant is $xy-yx=0$ and its rank is one.

Let $\rho=\crk M$. A nonzero $\rho$-minor has total degree at most
$\rho$. The polynomial identity estimate of Zippel and
Schwartz~\cite{Zippel,Schwartz} bounds the probability of missing it
by $\rho/|S|$ when the coordinates are sampled independently and
uniformly from a nonempty finite set $S$ in a field extension. This also bounds
the probability of underestimating the rank.
Bl\"aser, Jindal and Pandey~\cite{BJP} gave a deterministic approximation
scheme for the commutative rank of square matrix spaces over fields
with more elements than the matrix order. Here a bound on each
$\rk B_i$ permits exact computation.

\paragraph{Rank one and rank two.}
For $A=0$ and $B_i=u_i v_i^{\mathsf T}$, expand a $k$-minor by
Cauchy--Binet. For each $k$-element set $J$ of indices, the coefficient
of $\prod_{i\in J}x_i$ is a product of two minors, one from each vector
family. For a given $J$, some choice of rows and columns gives a
nonzero product precisely when the vectors indexed by $J$ are independent
in both families. Maximizing $|J|$ is linear
matroid intersection~\cite{Lovasz89,IKS}.
Ivanyos, Karpinski and Saxena~\cite{IKS} allow an arbitrary constant
term in the rank-one problem. Generalized Wong sequences also handle
spaces with a rank-one spanning set that need not be
given~\cite{IKQS}. For rank greater than one, expanding $B_i$ into
rank-one summands gives several occurrences of the same $x_i$.
Terms coming from different choices of summands can now have the
same monomial.

Important structured cases include alternating rank-two updates
from linear matroid parity~\cite{Lovasz80,Soma,Pak} and matrices
partitioned into $2\times 2$ blocks with a separate indeterminate
per block~\cite{IM,HI}. Aravind and Joglekar~\cite[\S5]{AJ}
discussed identity testing for read-twice determinants as an open problem.
If each variable occurs in at most $d$ positions, each $B_i$ is a sum
of at most $d$ scalar multiples of matrix units and has rank at most
$d$. A coefficient of bounded rank can itself be dense.

The earlier rank-two preprint~\cite{Matoya2} treats arbitrary affine
pencils with $\rk B_i\le 2$. It tracks interactions between ordered
pairs of blocks. The present proof replaces the analysis of those
interactions in dimension two by a finiteness argument on ordered
tuples. It gives a common center for an entire space of objectives.
The resulting constants can be very large.
Preserving auxiliary nonvanishing conditions also plays a role in
skew-symmetric completion~\cite{Pak} and on bounded-read arithmetic
formulas~\cite{Kintali}. Here a dense array of block interactions
takes the place of the tree structure of a formula.

\paragraph{What the other results compute.}
For $d=2$, both the explicit-matrix algorithm~\cite[Theorem~1]{Matoya2}
and the faster algorithm~\cite[Theorem~1.1]{MatoyaFast} return a minor
and a point witnessing the rank. The latter takes subcubic time on
factored inputs and charges separately for scanning dense matrices.
Here the output of Theorem~\ref{thm:main} is the rank alone. For square
pencils with integer weights on the variables,
\cite[Theorem~1.1]{MatoyaWeighted} finds the maximum weight of a
surviving determinant monomial or reports an identically zero determinant.
At zero weights this tests full rank, without giving the rank of a
singular pencil.

\paragraph{Commutativity matters.}
Deterministic algorithms for noncommutative rank include
\cite{GGOW,IQS}. Iwamasa~\cite{Iwamasa} proved a bound on the
blow-up size under a coefficient-rank hypothesis of precisely
the kind in Theorem~\ref{thm:main}. The two ranks can already differ
at $d=2$. The matrix
\[
  \begin{pmatrix}0&x&y\\-x&0&z\\-y&-z&0\end{pmatrix}
\]
has zero determinant and leading $2$-minor $x^2$, so its commutative
rank is two. Substitute the $2\times2$ matrices $I,E_{12},E_{21}$
for $x,y,z$, respectively, where $E_{ij}$ denotes a matrix unit. The
leading two block rows and columns give an invertible principal
submatrix. Its Schur complement is
$E_{21}E_{12}-E_{12}E_{21}=E_{22}-E_{11}$, invertible even in
characteristic two. Thus the $6\times6$ matrix is invertible, and the
blow-up rank alone need not give the answer here.

\paragraph{Small fields and uniformity.}
We work over an infinite extension when needed and account for its
operations in terms of operations over $K$. For each fixed $d$, the
finite tests are independent of the field and dimensions. The center
depends on the input entries. The proof gives neither a universal
black-box hitting set nor a single polynomial time bound for varying
$d$. The cost of constructing the fixed test list from $d$ is outside
the bound in Theorem~\ref{thm:main}.

\section{Turning a rank increase into a linear test}\label{sec:transfer}

Work for now over an infinite field $\F$. For an arbitrary input field
$K$ we will use $\F=K(t)$. This extension preserves the commutative
rank because each minor is a polynomial over $K$, and extending the
field preserves whether its coefficients vanish.

Assume $\rk B_i\le d$ for all $i$. Choose rank factorizations and pad
them with zero columns and rows as needed to obtain
$B_i=U_iV_i$ with $U_i\in\F^{r\times d}$ and $V_i\in\F^{d\times c}$.
Concatenate the $U_i$ horizontally to form $U$ and the $V_i$ vertically
to form $V$. Then
\[
  n=md,\qquad X(x)=\diag(x_1 I_d,\ldots,x_m I_d),\qquad
  M(x)=A+UX(x)V.
\]
We call the block index $i$ corresponding to $x_i$ a \emph{label}.
For $d=0$ the internal space $\F^n$ is zero-dimensional. We take the
empty determinant to be one. Section~\ref{sec:operations} gives the
algorithms for factorizations and inverses.

For any $n\times n$ matrix $C$ viewed as an $m\times m$ array of
$d\times d$ blocks, set
\[
 D_C(x)=I_n-X(x)C,\qquad \Delta_C(x)=\det D_C(x),\qquad
 R_C(x)=D_C(x)^{-1}X(x).
\]
We call $x$ \emph{regular} for $C$ if $\Delta_C(x)\ne0$, and use the
\emph{response matrix} $R_C(x)$ only at regular points. Zero is always
regular. For each $b\in\F^n$, the vector $w=R_C(x)b$ is the unique
solution of $w=X(x)(b+Cw)$.

\begin{lemma}[Rank test]\label{lem:rank}
Let $a\in\F^m$ be the current point, $P=M(a)$, and let
$G\in\F^{c\times r}$ be any generalized inverse satisfying $PGP=P$.
Set $C=-VGU$. For regular $x$,
\begin{equation}\label{eq:schur}
 \rk M(a+x)>\rk P
 \quad\Longleftrightarrow\quad
 (I_r-PG)\,U R_C(x)V\,(I_c-GP)\ne0.
\end{equation}
If there is any rank increase, there is one at a regular $x$.
\end{lemma}

\begin{proof}
Write $M(a+x)=P+UX(x)V$. We will replace it by a matrix $P'$ with
the same kernel whose image contains $\im P$. Define
\[
       W=R_C(x)V(I_c-GP),\qquad P'=P+UW .
\]
For $y\in\F^c$, the defining equation for the response with
$b=V(I_c-GP)y$ and $C=-VGU$ says that $w=Wy$ is the unique solution of
\[
       w=X(x)V\bigl(y-G(Py+Uw)\bigr).
\]
If $M(a+x)y=0$, substituting $w=X(x)Vy$ makes $Py+Uw=0$.
Uniqueness gives $Wy=X(x)Vy$, hence $P'y=0$. Conversely, if $P'y=0$,
the equation for $w=Wy$ gives $Wy=X(x)Vy$, so $M(a+x)y=0$. Thus
$P'$ and $M(a+x)$ have the same kernel and therefore the same rank.

Since $(I_c-GP)GP=0$, we have $P'GP=P$, whence
$\im P\subseteq\im P'$. The matrix $PG$ projects onto $\im P$.
Consequently the inclusion is strict precisely when
$(I_r-PG)P'\ne0$. Expanding this expression gives~\eqref{eq:schur}.

Finally, suppose $\rk M(a+x)>\rk P$. Choose a minor of order
$\rk P+1$ nonzero at $a+x$. Along the line $a+\lambda x$ this minor
is nonzero at $\lambda=1$, while $\Delta_C(\lambda x)$ is nonzero
at $\lambda=0$. Both polynomials have only finitely many roots.
Since $\F$ is infinite, some $\lambda$ avoids all of them.
\end{proof}

Each entry of the matrix on the right of~\eqref{eq:schur} is a
linear functional of $R_C(x)$. It therefore suffices to find a set of
regular displacements with the following property. Every linear
functional that is nonzero on some regular response is nonzero on at
least one response in the set. We can choose the set using $C$ alone
and then test ranks directly, without knowing which functional
witnesses an increase.

\subsection{Translation and restriction}\label{sec:translate}

We need to move the center and then vary only a few coordinates.
For regular $z$, put $R_0=R_C(z)$ and define
\[
 C^z=C+C R_0 C=C D_C(z)^{-1}.
\]
The last equality follows from $D_C(z)^{-1}=I_n+R_0 C$. In the
example of Section~\ref{sec:idea}, $U=V=I_m$ and $a=0$, giving
exactly the matrix used there. The translation identities are
\begin{align}
 D_C(z+y)&=D_{C^z}(y)D_C(z), \label{eq:gate}\\
 R_C(z+y)&=R_0+(I_n+R_0 C)R_{C^z}(y)(I_n+C R_0),\label{eq:translate}\\
 C^{z+y}&=(C^z)^y. \label{eq:iterate}
\end{align}
Indeed $C^zD_C(z)=C$, so the product in~\eqref{eq:gate} equals
$D_C(z)-X(y)C$ for every $y$. In particular $z+y$ is regular for
$C$ exactly when $y$ is regular for $C^z$. Under this condition,
multiply the right side of~\eqref{eq:translate} on the left by
$D_C(z+y)$. The two terms give
\[
    X(z)-X(y)CR_0 \quad\text{and}\quad X(y)(I_n+CR_0),
\]
whose sum is $X(z+y)$. Inverting~\eqref{eq:gate} and multiplying on
the left by $C$ proves~\eqref{eq:iterate}.

For a strictly increasing tuple $I=(i_1,\ldots,i_k)$ of labels, let
$C[I]$ be the principal block submatrix on $I$, and write
$y_I=(y_{i_1},\ldots,y_{i_k})$. If the support
$\supp y=\{i:y_i\ne0\}$ is contained in $I$, grouping the labels
of $I$ first gives
\[
 D_C(y)=\begin{pmatrix} D_{C[I]}(y_I)& *\\0&I_{n-kd}\end{pmatrix},
 \qquad X(y)=\begin{pmatrix} X(y_I)&0\\0&0\end{pmatrix}.
\]
Thus $\Delta_C(y)=\Delta_{C[I]}(y_I)$. At regular points, multiplication
by the inverse of this block triangular matrix shows that $R_C(y)$ is
$R_{C[I]}(y_I)$ padded with zeros. The same argument applies to $C^z$.

The right side of~\eqref{eq:translate} is affine in the new response.
So is $C^{z+y}=C^z+C^zR_{C^z}(y)C^z$. On the restriction to $I$,
a polynomial of total degree at most $h$ in the entries of either
$R_C(z+y)$ or $C^{z+y}$ therefore becomes a polynomial of total degree
at most $h$ in the entries of $R_{C^z[I]}(y_I)$. We measure degree
in response entries. After clearing denominators, the degree in the
original variables may grow with $m$.

\section{The algorithm and its guarantee}\label{sec:algorithm}

Fix a target degree $h_0\ge1$. A \emph{test} $b$ of arity $k_b$ is
a polynomial with integer coefficients in the entries of a
$k_b\times k_b$ array of $d\times d$ blocks. For an array $E$ on
$m$ labels, each strictly increasing $k_b$-tuple $I$ gives an
\emph{observation} $b(E[I])$ in $\F$. Different pairs $(b,I)$ count
separately even if their values agree. For a finite test family $\B$ set
\[
 \score(E)=\sum_{b\in\B}\ \sum_{I\text{ of arity }k_b}
            {\bf1}\{b(E[I])\ne0\}.
\]
The inner sum uses increasing tuples only, with one empty tuple when
$k_b=0$. For example, in Figure~\ref{fig:path}, the test of arity
two that reads the lower left entry of a $2\times2$ submatrix detects
$z_2$ on the tuple $(1,3)$.

Set $\deg 0=0$ and let $\alpha$ be the maximum arity, or zero if
$\B$ is empty. With $n=md$, put
\begin{equation}\label{eq:parameters}
 \begin{aligned}
  Q&=|\B|(m+1)^\alpha,&\quad h_*&=\max\bigl(\{h_0\}\cup\{\deg b:b\in\B\}\bigr),\\
  D&=n+h_*(n+1),& g&=1+(Q+1)D .
 \end{aligned}
\end{equation}
There are at most $(m+1)^\alpha$ tuples per test, so $0\le\score(E)\le Q$.
Section~\ref{sec:descent} uses $D$ to bound the number of excluded
values on a line and $g$ to guarantee a remaining choice.

Let $L\ge1$ and let $\Gamma$ be an ordered list of $g$ distinct field
elements. A displacement $y\in\F^m$ is \emph{small} if for some set $T$
of fewer than $L$ labels we have $y_i=0$ outside $T$ and $y_i\in\Gamma$
on $T$. Taking $T$ empty shows that zero is small even if $0\notin\Gamma$.

\begin{theorem}[Common center]\label{thm:center}
For fixed $d,h_0$ there exist a finite set $\B$ and a positive integer
$L$, independent of the infinite field and of $m$, with the following
property. For any $C$ and any such $\Gamma$, suppose $z$ is regular for $C$ and no small $y$ with $z+y$
regular satisfies $\score(C^{z+y})>\score(C^z)$. Then for every
polynomial $f$ over $\F$ of total degree at most $h_0$ in the entries of a response
matrix,
\[
 \begin{aligned}
 &\exists\,u\text{ regular for }C,\quad f(R_C(u))\ne0\\
 &\quad\Longleftrightarrow\
 \exists\,y\text{ small},\quad z+y\text{ regular for }C,\quad
 f(R_C(z+y))\ne0 .
 \end{aligned}
\]
The same center $z$ works for all $f$. The successful displacement
$y$ may depend on $f$.
\end{theorem}

We prove the common center theorem in Sections~\ref{sec:descent}
and~\ref{sec:finite}. First we use it to give the algorithm.
For rank take $h_0=1$ and fix the resulting $\B,L$. For now assume a list $\Gamma$ of $g$ distinct
elements is supplied. Section~\ref{sec:heights} constructs such lists
over $K(t)$ and $\Q$. Each scan visits every small displacement in the
order of Section~\ref{sec:loops}, retaining the first successful one.
At a singular point the probe returns a distinct failure flag.
\[
 \algname{Probe}(C,w)=
 \begin{cases}
   C D_C(w)^{-1}, & \rk D_C(w)=n,\\
   \text{failure},&\text{otherwise}.
 \end{cases}
\]

Each phase starts at a point $a$ with rank $k$. The score scans change only the center $z$, measured relative
to $a$. The final scan tests the original pencil at $a+z+y$, even when
$z+y$ would fail the probe. Only this scan can change $a$.

\par\noindent\begin{minipage}{\linewidth}
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\noindent\textbf{Algorithm 1}\quad Commutative rank of $A+\sum_i x_iB_i$
\par\noindent{\color{rulecolor}\rule{\linewidth}{.45pt}}
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item Obtain $\Gamma$, factor the coefficients to form $U,V$,
and set $a\gets0\in\F^m$.
\item Repeat $c$ times.
 \begin{enumerate}[label=(\alph*),leftmargin=1.7em]
 \item Evaluate $P=M(a)$. Compute $k=\rk P$ and $G$ with $PGP=P$.
       Set $C\gets -VGU$ and $z\gets0$.
 \item Repeat $Q$ times. Scan the small $y$. A trial succeeds if
       $E=\algname{Probe}(C,z)$ and $E'=\algname{Probe}(C,z+y)$ both
       succeed and $\score(E')>\score(E)$. If the scan succeeds,
       set $z\gets z+y$ for the first successful $y$. Otherwise keep $z$.
 \item Set $w\gets a+z$. Scan the small $y$ for $\rk M(w+y)>k$.
       If the scan succeeds, set $a\gets w+y$ for the first successful $y$.
       Otherwise keep $a$ unchanged.
 \end{enumerate}
\item Return $\rk M(a)$.
\end{enumerate}
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\end{minipage}\par\smallskip

\begin{proposition}\label{prop:correct}
Assuming Theorem~\ref{thm:center} and $\rk B_i\le d$ for every $i$,
Algorithm~1 returns $\crk M$ over an infinite field.
\end{proposition}

\begin{proof}
At the start of a phase the displacement zero is regular. Each accepted
move preserves regularity and increases an integer in $[0,Q]$. A failed
scan leaves all subsequent passes of the same inner loop unchanged.
If all $Q$ scans succeed, the score has reached $Q$. Either way, the
hypothesis of Theorem~\ref{thm:center} holds when the inner loop ends.
Only the count must increase. Individual nonzero observations may disappear.

If any point has rank greater than $k$, Lemma~\ref{lem:rank} gives
a regular improvement. Some entry on the right of~\eqref{eq:schur}
is then a linear objective with a nonzero value. The common center
theorem gives a small $y$ making $z+y$ regular and the same entry
nonzero. By~\eqref{eq:schur}, $\rk M(a+z+y)>k$. The final
scan of the phase will thus find a strict rank increase. Its own
first successful point need only pass the numerical rank test.

Every specialization has rank at most $\crk M$, by vanishing of all
larger minors. Over an infinite field a nonzero minor of order $\crk M$ is
nonzero at some point, by induction on the number of variables using
the univariate root bound. Thus this bound is attained. Every unsuccessful
phase has therefore already attained the answer. If all $c$ phases
improve, the rank reaches at least $c$, the column bound. This also
proves the assertion for $c=0$.
\end{proof}

Two choices matter for implementation. The proof will establish the
existence of a useful move without identifying a particular test for
the algorithm to select. Any strict score increase suffices. Also,
the inner loop carries the cumulative displacement $z$ from one pass
to the next. Each probe recomputes its array from the original $C$ of
the phase. This lets us bound the sizes of intermediate scalars without
iterating inverses of previously computed matrices.

\bigskip
\phantomsection
\pdfbookmark[2]{Notation and order of choices}{key}
\label{sec:key}
\noindent{\large\bfseries\color{ink}Notation and order of choices in the common center theorem\par}
\smallskip\noindent
Fix $d,h_0$ first. Lemma~\ref{lem:finite} supplies $\B,L$ independently of
the field, the number $m$ of labels and the array $C$. The center $z$ can
depend on $C$. Once chosen, it serves every objective.
\medskip

\noindent\begin{tabularx}{\linewidth}{@{}p{.205\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Notation} & \textbf{Role}\\
\midrule
$a,\ z,\ y$ &
Starting point of a phase, displacement to the center and trial move from
the center. We test rank at $a+z+y$. Only $y$ must have support of size
less than $L$.\\[4pt]
$R_C(x),\ C^x$ &
At a regular point $x$, evaluate the objective on the response $R_C(x)$
and compute the score on the array $C^x=C+CR_C(x)C$.\\[4pt]
$b,\ I,\ b(E[I])$ &
An integer test polynomial, an increasing tuple of length $k_b$ and the
resulting observation. Equation~\eqref{eq:wake} will express an observation
as the value of an objective.\\[4pt]
$h_0,\ h,\ h_*$ &
The initial degree bound is $h_0$. The degree $h$ used to check adequacy
can depend on the tuple. For the grid we use $h_*$, the maximum of
$h_0$ and all test degrees.\\[4pt]
$Q,\ D,\ g$ &
Bounds on the number of observations and the number of excluded values
for one condition on a line, followed by the grid size
$g=(Q+1)D+1$ from~\eqref{eq:parameters}.\\
\bottomrule
\end{tabularx}

\medskip\noindent
\textbf{Order of proof.}\quad
Section~\ref{sec:descent} assumes Lemma~\ref{lem:finite}, shrinks the support
with Lemma~\ref{lem:sparse} and moves to the grid with Lemma~\ref{lem:line}.
Section~\ref{sec:finite} then proves Lemma~\ref{lem:finite}
using Lemmas~\ref{lem:pivot} and~\ref{lem:division}.

\clearpage
\phantomsection
\pdfbookmark[1]{A guide to the common center proof}{guide}
\label{sec:guide}
\noindent{\small\sffamily\bfseries\color{sea}A GUIDE TO SECTIONS \ref{sec:descent} AND \ref{sec:finite}\par}
\smallskip
\noindent{\Large\bfseries\color{ink}What can a small move accomplish?\par}
\medskip
\noindent
Return to the bidiagonal example of Section~\ref{sec:idea} with three
variables. Write $e_2=(0,1,0)^{\mathsf T}$. For $C=-G$ we have
\[
 C=\begin{pmatrix}0&0&0\\-1&0&0\\0&-1&0\end{pmatrix},\quad
 R_C(x)=\begin{pmatrix}
 x_1&0&0\\ -x_1x_2&x_2&0\\
 {\color{accent}x_1x_2x_3}&-x_2x_3&x_3
 \end{pmatrix},\quad
 C^x=\begin{pmatrix}0&0&0\\-1&0&0\\{\color{sea}x_2}&-1&0\end{pmatrix}.
\]
The objective $f_0(Y)=Y_{31}$ detects a rank increase. At the origin
it needs all three labels. Now watch the entry in the same position
of the changed array. Its value is
$(C^x)_{31}=(C+CR_C(x)C)_{31}=x_2$. Moving to $e_2$ makes this
entry nonzero while the rank stays two. From that center the original
objective at $e_2+(u,0,v)^{\mathsf T}$ has value $uv$.

\centermoves{rank $2$}{rank $2$, new nonzero entry}{rank $3$}
\noindent
The entry illustrates the role of an observation. We make no assumption
that the test list constructed below contains this particular test.

\qheading{What Section~\ref{sec:descent} needs.}
A large set of labels must contain a tuple on which one label can be
omitted, even after suitable changes outside the tuple
(Lemma~\ref{lem:finite}). Suppose that the original objective is nonzero at
some regular point. Lemma~\ref{lem:sparse} then gives a point of small
support for \emph{either} that objective \emph{or} a previously zero
observation. A line argument preserves the old
nonzero observations while moving to the grid. At a center with no
possible score increase, only the original objective can remain.

\qheading{What Section~\ref{sec:finite} supplies.}
At a fixed degree we compare two column spaces. Equality allows a label
to be omitted. We must then make that equality persist, even if doing
so requires a higher degree. Short proofs of Higman's lemma and the finite Ramsey theorem appear on page~\pageref{sec:tools}.

\medskip\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Tool} & \textbf{Where it enters the proof}\\
\midrule
Higman's lemma \cite{Higman} &
At a fixed degree, a long enough sequence of pivots must contain a match under relabeling. On a homogeneous array this forces equality of the spaces on some tuple
(\S\ref{sec:first-order}).\\[3pt]
Dickson's lemma \cite{Dickson} and Higman's lemma &
Across degrees, the leading monomials of new equations cannot
keep avoiding divisibility by earlier ones under relabeling
(\S\S\ref{sec:second-order}--\ref{sec:tree}).\\[3pt]
K\"onig's infinity lemma &
A finitely branching tree with no infinite branch is finite.
This turns both arguments into finite bounds.\\[3pt]
Finite Ramsey theorem \cite{Ramsey} &
Once the tests are fixed, every sufficiently large set has a subset
on which the vanishing of each test is independent of the tuple (\S\ref{sec:tree}).\\
\bottomrule
\end{tabularx}

\smallskip\noindent
To compare scores, the algorithm evaluates the fixed tests and counts
nonzero observations. It need never identify the special tuples, pivots
or equations singled out in the proof.
\clearpage

\section{From local information to a common center}\label{sec:descent}

We work over an infinite field $\F$. Call $x$ a \emph{witness} for an
objective $f$ at $C$ if $\Delta_C(x)\ne0$ and $f(R_C(x))\ne0$.
We first seek a witness with few nonzero coordinates, allowing
arbitrary field values. Only in Section~\ref{sec:grid} will we require
the coordinates we use to lie in the grid.

\qheading{What it means to omit a label.}
For an array $E$ on $k$ labels let $\mathcal L_h(E)$ be the assertion
\begin{quote}
Every polynomial of total degree at most $h$ in the response entries
that has a witness at $E$ has one with at least one coordinate zero.
\end{quote}
The omitted coordinate can depend on the polynomial. In the three-label
example on page~\pageref{sec:guide}, $Y_{31}$ shows that $\mathcal L_1(C)$
fails. Thus we cannot demand this property of every array.

Suppose we intend to omit a label in $I$ from a witness on a larger
set $S$. First choose a regular displacement $v$ supported on $S\setminus I$
to fix the coordinates outside the tuple. By~\eqref{eq:translate} the array on which we must omit a label
is now $C^v[I]$. How can a condition checked on $C[I]$ help? We specify
which observations of $C[I]$ must persist.

\qheading{An outside coordinate can destroy the local property.}
Return to $C$ on page~\pageref{sec:guide} and take $I=(1,3)$. Change the
second coordinate, which lies outside $I$, from zero to one. The two
arrays $E=C[I]$ and $E'=C^{e_2}[I]$ and their responses are
\[
\begin{aligned}
 E&=\begin{pmatrix}0&0\\0&0\end{pmatrix},&
 R_E(u,v)&=\begin{pmatrix}u&0\\0&v\end{pmatrix},\\
 E'&=\begin{pmatrix}0&0\\1&0\end{pmatrix},&
 R_{E'}(u,v)&=\begin{pmatrix}u&0\\uv&v\end{pmatrix}.
\end{aligned}
\]
All points are regular for both arrays. At $E$ every objective of
degree at most one has value $\lambda_0+\lambda_1u+\lambda_2v$. If this vanishes on both axes,
then $\lambda_0=\lambda_1=\lambda_2=0$. Thus $\mathcal L_1(E)$ holds. At $E'$ the lower left
response entry $uv$ vanishes on both axes, so $\mathcal L_1(E')$ fails.

The test $b(T)=T_{21}$ on the array detects the change, since
$b(E)=0$ and $b(E')=1$. With this test, the loss of the freedom to omit
a label inside the tuple has a useful consequence. \emph{The outside
coordinate alone made a previously zero observation nonzero.}

\qheading{Stability.}
Fix a finite family of tests $\B$. A change from $E$ to $E'$ of the
same shape over the same field is \emph{stable at degree $h$} if, for
each $b\in\B$ and increasing tuple $J$ of its arity,
\[
\begin{aligned}
 b(E[J])\ne0 &\ \Longrightarrow\ b(E'[J])\ne0,\\
 b(E[J])=0\quad\text{and}\quad\deg b\le h
   &\ \Longrightarrow\ b(E'[J])=0 .
\end{aligned}
\]
Here $\deg b$ is taken over $\Z$ before evaluation. A high-degree zero
is allowed to become nonzero. The first implication lets us keep old
information. The degree cutoff in the second will let us use a failed
zero test as a new objective of controlled degree.

Call $E$ \emph{adequate at degree $h$} if $\mathcal L_h(E')$ holds
after every such stable change, including $E'=E$. This definition
permits arbitrary changes satisfying the two implications. We will
apply it to translations followed by restriction.

\begin{lemma}[Finite observations]\label{lem:finite}
For fixed $d,h_0$ there are a finite test family $\B$ and a positive
integer $L$ such that, over every infinite field, for every array $E$
of $d\times d$ blocks and every set $S$ of at least $L$ labels, some
nonempty increasing tuple $I$ in $S$ has $E[I]$ adequate at some
degree $h\ge h_0$.
\end{lemma}

Section~\ref{sec:finite} proves this lemma. Only $\B$ and $L$ must be
chosen in advance. Both the tuple and the degree can depend on $E,S$.
The freedom to choose the degree is essential to our proof.

\subsection{How to change objectives while shrinking the support}\label{sec:shrink}

Keep $C$ fixed. Suppose the original objective $f_0$, of degree at most
$h_0$, has a witness. For each observation $b(C[I])$ define
\begin{equation}\label{eq:wake}
                    f_{b,I}(Y)=b\big((C+CYC)[I]\big).
\end{equation}
Since $C+CYC$ is affine in $Y$, this polynomial has degree at most
$\deg b$. At a regular $x$ its value on $R_C(x)$ is $b(C^x[I])$.
Thus a change from zero to nonzero provides a witness in its own right.

In this subsection consider $f_0$ with assigned bound $h_0$ and the
objectives $f_{b,I}$ with assigned bound $\deg b$ for which
$b(C[I])=0$. The assignment refers to the original array $C$ throughout.

\begin{lemma}[Shrinking the support]\label{lem:sparse}
Under Lemma~\ref{lem:finite}, at least one of these objectives has a
witness supported on fewer than $L$ labels.
\end{lemma}

\begin{proof}
\emph{Choose a smallest eligible set.}
For each $S$ let $\beta(S)$ be the least $h\ge h_0$ for which some
nonempty tuple $I$ in $S$ has $C[I]$ adequate at degree $h$. Use
$+\infty$ for an empty minimum. A smaller set offers fewer possible
tuples, all taken from the same $C$. Hence
\begin{equation}\label{eq:least}
                  T\subseteq S\quad\Longrightarrow\quad
                  \beta(T)\ge\beta(S).
\end{equation}
A set $S$ is eligible if some objective with assigned bound at most
$\beta(S)$ has a witness supported on $S$. This means its support is
\emph{contained} in $S$. The full label set is eligible by $f_0$.
Choose an eligible $S$ of least size, with objective $f$ and witness $x$.

Suppose $|S|\ge L$. Lemma~\ref{lem:finite} gives a nonempty $I\subseteq S$
realizing the minimum $h=\beta(S)$. To contradict minimality it suffices
to obtain a witness on a proper subset $T$ for any of our objectives
with bound at most $h$, since $h\le\beta(T)$.

\smallskip\noindent
\emph{Fix the outside coordinates.}
Write $x=z+y$ with $z$ supported on $S\setminus I$ and $y$ on $I$.
Choose $\lambda\in\F$ so that, with $v=\lambda z$,
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v$ is regular and every observation nonzero on $C$ is nonzero
on $C^v$,
\item $v+y$ is a witness for $f$.
\end{enumerate}
The conditions in (a) hold at $\lambda=0$, and (b) holds at $\lambda=1$.
Each condition excludes only finitely many values, since clearing
denominators gives a univariate polynomial nonzero at the indicated
parameter. There are finitely many observations and the field is
infinite, so one parameter works for both.

\smallskip\noindent
\emph{Case 1. A low-degree zero becomes nonzero.}
Suppose $b(C[J])=0$ and $b(C^v[J])\ne0$ for some subtuple $J$ of
$I$ with $\deg b\le h$. Then $v$ alone witnesses $f_{b,J}$, by
\eqref{eq:wake}. Its support lies in $T=S\setminus I$, a proper subset.
This gives the contradiction with a \emph{different} objective if necessary.

\smallskip\noindent
\emph{Case 2. All low-degree zeros on $I$ persist.}
Together with (a), this implies that $C[I]\to C^v[I]$ is stable
at degree $h$. Adequacy gives $\mathcal L_h(C^v[I])$. After translation
by $v$ and restriction to $I$, the polynomial $f$ becomes a polynomial
of degree at most $h$ in $R_{C^v[I]}(y_I)$, as shown in
Section~\ref{sec:translate}. It has witness $y_I$ by (b).
Obtain another witness with one coordinate $i\in I$ zero, pad it by zeros
outside $I$, and add $v$. Regularity follows from~\eqref{eq:gate}.
Since $v_i=0$, we have a witness for the \emph{same} $f$ on
$T=S\setminus\{i\}$. This also contradicts minimality.
\end{proof}

The quantity that strictly decreases in both cases is $|S|$.
The degree of the objective may increase. Inequality~\eqref{eq:least}
makes the increase harmless precisely because $\beta$ is always
computed using $C$, even when the proof considers $C^v$.

\subsection{Moving onto the grid and recovering the original objective}\label{sec:grid}

We now rule out the auxiliary outcome of Lemma~\ref{lem:sparse} at a
center where no small regular move increases the score. A newly
nonzero observation is useful for this purpose only if we control what
happens to the old nonzero observations.

\begin{lemma}[Excluded values on a line]\label{lem:line}
Let $f$ have degree at most $h$ in the entries of a response matrix.
On any affine line $x(t)=u+tw$ containing a witness at $C$, at most
$n+h(n+1)$ parameters fail to give a witness, counting singular
points as failures.
\end{lemma}
\begin{proof}
Along the line write $\Delta=\Delta_C(x(t))$ and
$J=\adj(D_C(x(t)))X(x(t))$. Their entries have degrees at most $n$
and $n+1$, respectively. On expanding $\Delta^{h+1}f(J/\Delta)$,
a monomial of degree $j\le h$ retains $h+1-j$ factors of $\Delta$.
Thus the result is a polynomial of degree at most $n+h(n+1)$,
divisible by $\Delta$. It vanishes at every singular point and, at a
regular point, exactly when $f(R_C(x(t)))=0$. It is nonzero at a
witness. The univariate root bound proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:center} assuming Lemma~\ref{lem:finite}]
\emph{First let the center be zero.}
Suppose $f_0$ has a witness. Lemma~\ref{lem:sparse} gives a witness $u$
on a set $T$ with $|T|<L$ for one of the specified objectives, say $f$.
We will preserve its success together with every observation initially
nonzero on $C$. Express the latter as objectives by~\eqref{eq:wake}.

On the line $\lambda u$, the selected objective has a witness at
$\lambda=1$ and each of the old nonzero observations at $\lambda=0$.
By Lemma~\ref{lem:line} a common parameter exists. This gives a point
supported on $T$ meeting all requirements at once.

Now vary one coordinate of $T$ at a time. On each coordinate line
the current point meets all the requirements. There are at most $Q+1$
of them, each of degree at most $h_*$ in the response, so they exclude
at most $(Q+1)D$ values in total. By~\eqref{eq:parameters} the grid
has one more element than this bound. Choose an allowed grid value,
keep it fixed, and proceed to the next coordinate.

The resulting $y$ is small and regular. If $f$ came from an initially
zero observation, that observation would now be nonzero, with every
old nonzero observation retained. This would strictly increase the score,
contrary to the hypothesis. Hence $y$ witnesses $f_0$.

\smallskip\noindent
\emph{Now let $z$ be any regular center as in the theorem.}
Use $C^z$ as the starting array and compose $f_0$ with the affine map
on the right of~\eqref{eq:translate}. This preserves the degree bound.
A witness $u$ gives a translated witness $u-z$.
Equations~\eqref{eq:gate} and~\eqref{eq:iterate} identify regularity and
scores, so the zero-center case gives a small $y$ with $z+y$ a witness
for $f_0$. The reverse implication follows by taking $u=z+y$.
\end{proof}

\section{Why a finite family of tests suffices}\label{sec:finite}

It remains to prove Lemma~\ref{lem:finite}. We need tests that work
before we know either the input or the field. First we will detect
whether a tuple lets us omit a label at a \emph{fixed} degree $h$.
Then we will ask whether the same conclusion survives every stable
change. Only the second question requires us to reconsider the degree.

\subsection{A local criterion from coefficient spaces}\label{sec:spaces}

\qheading{Replace a family of objectives by one vector.}
For an array $E$ on $k$ labels put $\Delta=\Delta_E(x)$ and
$J=\adj(D_E(x))X(x)$. At a regular point $R_E(x)=J/\Delta$.
Form the vector polynomial
\begin{equation}\label{eq:tensor}
                V_{h,E}(x)=\Delta\,(\Delta,\vecc J)^{\otimes h}.
\end{equation}
Here $\vecc$ lists matrix entries. To index a coordinate of this vector,
choose one of $\Delta$ and the entries of $J$ in each of $h$ slots,
multiply the chosen quantities, and multiply once more by $\Delta$.
We write $\ast$ for the first choice and $(i,u,j,v)$ for the entry
in row $(i,u)$, column $(j,v)$, where $i,j\in[k]=\{1,\ldots,k\}$
and $u,v\in[d]$.

At a regular point the vector is
$\Delta^{h+1}(1,\vecc R_E(x))^{\otimes h}$. Every monomial of degree
at most $h$ in response entries occurs in the tensor, with unused slots
filled by $1$. For instance, at $h=2$ the slots $(\ast,(i,u,j,v))$
give a linear term after division by $\Delta^3$. Thus for each
objective $f$ of degree at most $h$ there is a linear functional $\ell$
with
\[
             \ell(V_{h,E}(x))=\Delta^{h+1} f(R_E(x))
             \qquad(\Delta\ne0).
\]
The extra factor of $\Delta$ in~\eqref{eq:tensor} makes the entire vector
zero at a singular point. Hence $f$ has a witness if and only if
$\ell(V_{h,E}(x))$ is a nonzero polynomial. For the reverse implication
we use that $\F$ is infinite.

\qheading{Which columns can be detected?}
Write $V_{h,E}(x)=\sum_\nu v_\nu x^\nu$ and let $A_h(E)$ be the matrix
with columns $v_\nu$. A witness exists precisely when $\ell(v_\nu)\ne0$
for some column. The row indices are tensor positions, the column
indices are monomials in $x$, and the entries are polynomial functions
of the blocks of $E$. Fix a common finite set of columns for each
$d,h,k$ by first treating the entries of $E$ as indeterminates over
$\Z$ and taking the union of the supports of the coordinates of
\eqref{eq:tensor}. Specialization to a field can make columns zero but
cannot add a monomial outside this set.

For every increasing injection $\iota\colon [j]\to[k]$ with $j<k$,
take $A_h(E[\iota])$, where $E[\iota]$ restricts to the image in its
given order. Map each tensor position to the ambient position by
relabeling its endpoints via $\iota$, leaving $\ast$ and the internal
indices unchanged. Fill all other positions with zeros. Combine these
padded columns over all proper restrictions, including the empty one,
to obtain $A_h^-(E)$. Denote zero padding of both points and tensor
vectors by $\iota_*$. We have
\[
                V_{h,E}(\iota_* y)=\iota_* V_{h,E[\iota]}(y).
\]
Section~\ref{sec:translate} gives $\Delta_E(\iota_* y)=\Delta_{E[\iota]}(y)$. At regular
points the response is padded by zeros, and at singular points both
vectors vanish.

Consider the two column spaces
\[
 P_h(E)=\im A_h^-(E),\qquad
 U_h(E)=\im[\,A_h(E)\mid A_h^-(E)\,].
\]
By definition $P_h(E)\subseteq U_h(E)$. Our criterion is
\begin{equation}\label{eq:equalspaces}
                         U_h(E)=P_h(E).
\end{equation}
To see why it implies $\mathcal L_h(E)$, take a witness for $f$.
Its functional $\ell$ detects some column of $A_h(E)$. By
\eqref{eq:equalspaces} this column is a linear combination of padded
columns, so $\ell$ detects at least one of them. For its restriction
$\iota$, the polynomial $\ell(\iota_* V_{h,E[\iota]}(y))$ has a nonzero
coefficient. It has a nonzero value at some $y$, and the padding
identity gives a witness $\iota_*y$ with a zero outside the image of
$\iota$. This proves the criterion. In particular, if the equality
holds after every stable change, the array is adequate.

\qheading{The missing column in the three-label example.}
Take $h=d=1$ and $C$ from page~\pageref{sec:guide}. Here $\Delta=1$.
Write $e_\ast$ and $e_{ij}$ for the corresponding coordinate vectors.
The column of $x_1x_2x_3$ is $e_{31}$. Every proper restriction makes
the entry $(3,1)$ of the padded response zero. Reading that entry
therefore detects $e_{31}$ and annihilates $P_1(C)$.
This is exactly the obstruction we saw at the origin.

Now take $E=C^{e_2}$. Direct multiplication gives
$(R_E(x))_{31}=x_1x_3+x_1x_2x_3$. Both monomials have column $e_{31}$.
The restriction $x_2=0$ already supplies this column.
All other columns come from monomials using at most two labels or
are zero, so $U_1(E)=P_1(E)$. A term using every label may still be
present. What matters is whether its coefficient adds a new direction.

The two examples concern different sets of labels. On the two
endpoints in Section~\ref{sec:descent}, both coordinates were needed
to make $uv$ nonzero. With all three labels available we can omit
the middle coordinate and still keep the $uv$ term. A direct proof
by matrix differences appears on page~\pageref{sec:correspondence}.

\qheading{Why append the proper columns to $U_h$?}
For every proper inclusion $\iota$, we have
\[
                     \iota_* U_h(E[\iota])\subseteq P_h(E).
\]
Each original column on the smaller array is a proper column on the
larger one, and a proper restriction of a restriction is still proper.
Linearity gives the inclusion for the whole space. We will use it to
move a pivot from one size to a larger size.

\subsection{At a fixed degree, pivot positions must repeat under relabeling}\label{sec:first-order}

We recall two facts about orders. A reflexive, transitive relation
$\preceq$ is a \emph{well-quasi-order} if every infinite sequence has
indices $i<j$ with $a_i\preceq a_j$. We use the following forms.
\begin{itemize}
\item \textbf{Dickson's lemma}~\cite{Dickson} gives this property for
$\N^r$ with componentwise comparison, for each fixed $r$.
Indeed, a sequence of natural numbers has an infinite nondecreasing
subsequence. Extract such a subsequence successively in each coordinate.
\item \textbf{Higman's lemma}~\cite{Higman} gives it for finite words
over a well-quasi-ordered alphabet. One word lies below another if its
letters can be matched, in order, to greater or equal letters in the
second word. The matched letters need not be consecutive.
\end{itemize}
We first use a finite alphabet with equality. In
Section~\ref{sec:second-order} the letters will be exponent vectors
ordered by Dickson's lemma.

\qheading{From minors to pivots.}
Order the slots by putting $\ast$ first, followed by the entries in
lexicographic order $(i,u,j,v)$. Order the length-$h$ positions
lexicographically. Increasing relabelings preserve this order.
A \emph{pivot} of a subspace is the first nonzero position of some
vector in it. For the column space of a matrix, a position is a pivot
exactly when appending that row to the preceding rows increases rank.
Indeed the kernel of the row prefix then shrinks, so some combination of
columns vanishes on the preceding rows and is nonzero on the new one.

Thus the number of pivots equals the dimension. The ranks of all
prefixes, hence the pivot set, are determined by which minors are zero.
Use as tests the minors of $A_h^-(E)$ and of $[\,A_h(E)\mid A_h^-(E)\,]$.
There are finitely many integer polynomials for each $d,h,k$.
Since the spaces are nested, if~\eqref{eq:equalspaces} fails there is a
pivot of $U_h(E)$ missing from $P_h(E)$.

\qheading{Compare positions on different label sets.}
A position on $i$ labels embeds in a position on $j$ labels if a
strictly increasing injection $[i]\to[j]$ sends the former to the
latter. The injection must be defined on \emph{all} $i$ labels.
To encode a position, record the constant slots and the two internal
indices of each remaining slot. These data have finitely many choices
for fixed $d,h$. Then form a word of length $i$. Its letter at a label
has two bits per slot, recording whether that label is used as the
row or the column endpoint there. Put two zero bits for a constant slot.

For example, when $d=h=1$, the position $(3,1)$ on three labels embeds
as $(5,2)$ on five labels by the injection $(2,3,5)$. In the following
words the matched letters are highlighted.
\[
\begin{array}{c@{\qquad}ccccc}
 \text{label} &1&2&3&4&5\\
 (3,1)\ \text{relabeled} &&\color{sea}{01}&\color{sea}{00}&&\color{sea}{10}\\
 (5,2) &00&\color{sea}{01}&\color{sea}{00}&00&\color{sea}{10}
\end{array}
\]
The unused middle label must fit between the endpoints. Discarding
its $00$ would incorrectly allow the target $(3,2)$.

With the fixed slot data equal, matching the letters by equality as
a subsequence gives precisely such an injection. Higman's lemma,
after passing to a subsequence with the same fixed data, proves that
positions are well-quasi-ordered. In particular there is a bound
$b(d,h)$ such that any choice of one position at each size
$1,\ldots,b(d,h)$ contains an earlier position embedding in a later one.
Otherwise the tree of finite choices with no such pair has arbitrarily
long branches. Each size offers only finitely many positions, so we
could choose a child with arbitrarily long continuations at every step
and obtain an infinite branch. This is K\"onig's infinity lemma, and
the branch contradicts the well-quasi-order.

An array is \emph{homogeneous} for a family of tests if, for each test,
its value is either always zero or always nonzero on the increasing
tuples of its arity. The actual nonzero values need not agree. Tests
of arity zero have just one tuple.

\begin{lemma}[A tuple with no new pivot]\label{lem:pivot}
Suppose $E$ has at least $b(d,h)$ labels and is homogeneous for the
above minor tests at all sizes up to $b(d,h)$. Some nonempty initial
segment of length at most $b(d,h)$ satisfies~\eqref{eq:equalspaces}
at degree $h$.
\end{lemma}
\begin{proof}
Write $E_i$ for the first $i$ labels of $E$. If the conclusion fails,
choose at every size $i$ a pivot $p_i$ of $U_h(E_i)$ absent from
$P_h(E_i)$. Take $i<j$ and $\iota\colon[i]\to[j]$ sending $p_i$ to $p_j$.
Two distinct steps give the contradiction.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Change the tuple at the same size.} Homogeneity gives
$E_i$ and $E_j[\iota]$ identical minor statuses. Thus $p_i$ is also
a pivot of $U_h(E_j[\iota])$.
\item \emph{Pass to the larger size.} Pad a vector witnessing this
pivot along $\iota$. It belongs to $P_h(E_j)$ by the inclusion above.
Its first nonzero position is $p_j$, since relabeling preserves order
and the inserted entries are zero. This contradicts the choice of $p_j$.
\end{enumerate}
\end{proof}

\subsection{Why the degree may have to change}\label{sec:obstruction}

Lemma~\ref{lem:pivot} gives equality on one tuple. Suppose a stable
change $E\to E'$ there destroys the equality, with all the relevant
minor tests included in $\B$. The two pivot sets cannot both have
remained unchanged. Some minor must have changed its zero status and,
by stability, the change is from zero to nonzero. That minor must have
degree greater than $h$ in the block entries.

This is the obstruction. In Lemma~\ref{lem:sparse}, switching to a
test of degree greater than $h$ could destroy eligibility. Simply
increasing $h$ changes the tensor in~\eqref{eq:tensor} and hence the
minors we need to watch. We will instead retain an equation extracted
from each failure, together with a nonvanishing condition on its
leading coefficient. Once we record $q=0$, we take the next degree
to be at least $\deg q$, so that future stable changes preserve the
equation. We add only equations whose leading term cannot be canceled
by earlier ones. The next two subsections show why we can meet this
requirement and why only finitely many additions are possible.

\subsection{Across degrees, compare leading monomials by divisibility}\label{sec:second-order}

\qheading{Distinguish the first label.}
In a $k$-label array, $k\ge1$, split the indeterminates for the entries
into two groups. Put in $Y$ every entry of a block meeting the first
label, including its diagonal block. Put the remaining entries in $Z$.
Here $Y$ denotes a group of indeterminates for array entries. In
\eqref{eq:wake} the same letter denoted a response matrix.
Thus for three labels the pattern of blocks is
\[
 \begin{pmatrix}
   Y&Y&Y\\Y&Z&Z\\Y&Z&Z
 \end{pmatrix}.
\]
These letters indicate groups of different variables. We regard a test
as an element of $\Z[Z][Y]$. Each coefficient is itself a test on
$k-1$ labels. This drop in the number of labels will let us handle a
vanishing leading coefficient.

Order the $Y$ variables by taking the diagonal block first, then for
$j=2,\ldots,k$ the blocks $(1,j),(j,1)$ in that order. Use a fixed
lexicographic order within each block. Order exponent vectors
lexicographically with the first variable most significant. At fixed
$k,d$ this is a well-order. Adding the same exponent vector to both
sides preserves a strict inequality.

A \emph{rule} consists of an equation and a condition, called its
\emph{guard}, for a nonzero integer polynomial $q$ on $k$ labels,
\[
                q=0,\qquad \lc_Y(q)\ne0 .
\]
The rule holds on an array if both conditions hold on every increasing
$k$-tuple, with the guard evaluated on the last $k-1$ labels of the
tuple. A \emph{history} is a finite list of rules. An array satisfying
all of them continues to do so on every ordered restriction.

\qheading{What the second order compares.}
Record the leading $Y$ monomial of $q$ by its diagonal exponent
vector in $\N^{d^2}$ and a word of length $k-1$ in $\N^{2d^2}$.
Each letter gives the exponents on the two blocks meeting the
corresponding label and the first label. Keep every zero letter.
One record divides another under an embedding if its diagonal vector
is componentwise smaller or equal and its word embeds as a subsequence
with componentwise comparison of matched letters.

For instance, for $d=1$ write $t_{ij}$ for the entry at $(i,j)$. The
polynomial and its record
\[
 q=t_{22}t_{11}t_{12}t_{31}^2-t_{33},
 \qquad \bigl(1\,;\,(1,0),(0,2)\bigr)
\]
have guard $t_{22}\ne0$. Under the increasing injection $(1,3,4)$
into four labels the record becomes
$\bigl(1\,;\,(0,0),(1,0),(0,2)\bigr)$ and the guard becomes
$t_{33}\ne0$. This comparison keeps the first label fixed.

By Dickson's lemma both the diagonal vectors and the letters are
well-quasi-ordered. From an infinite sequence of records, first
extract a subsequence with nondecreasing diagonal vectors. Higman's
lemma on its words gives a comparable pair. Crucially, the record
format depends on $d$ alone, even though the degrees can now vary.

A comparison realizes divisibility of the actual monomials after
increasing relabeling. Such a relabeling inserts zero exponents, so
it preserves strict lexicographic comparison. The substitution on
the $Z$ variables is injective. Thus the old leading coefficient,
after relabeling, is still the coefficient of the renamed leading
monomial. This statement concerns formal polynomials over $\Z$.
The guard ensures that the coefficient also survives evaluation.

\subsection{Extracting an equation from a changed minor}\label{sec:division}

Call a rule \emph{fresh} if no earlier record in the history divides
its leading record under an embedding. There is a reason to insist
on freshness. When an earlier record divides the one at hand, we
can use its equation to cancel the leading term and its guard to keep
the two evaluations distinct.

\begin{lemma}[Finite alternatives]\label{lem:division}
Fix a history and an integer polynomial $p$ on $k$ labels. There is
a finite list of rules depending only on these data with the following
property. If $E,E'$ on $k$ labels over the same field satisfy the
history and $p(E)=0$, $p(E')\ne0$, then some fresh rule on the list
has its equation and guard satisfied on a tuple of $E$.
\end{lemma}

\begin{proof}
Induct first on $k$ and, at fixed $k$, on the leading $Y$ monomial
of $p$. At $k=0$ the evaluations agree. For $p=0$ the hypotheses
are also impossible. Otherwise let the leading monomial be $Y^\beta$.

\smallskip\noindent
\emph{An old record divides the new one.}
Fix a witnessing rule and embedding. Write $q$ for its renamed
polynomial, with leading monomial $Y^\alpha$. The componentwise
inequality $\alpha\le\beta$ permits the cancellation
\begin{equation}\label{eq:division}
             p'=\lc_Y(q)\,p-\lc_Y(p)\,Y^{\beta-\alpha}q .
\end{equation}
The leading terms cancel and all other terms are strictly smaller.
The old equation holds at both arrays, and its guard holds there too.
In particular,
\[
             p'(E)=0,\qquad
             p'(E')=\lc_Y(q)(E')\,p(E')\ne0 .
\]
Here the coefficient is evaluated on the trailing labels. Thus the
recursive list for $p'$ suffices. If $p'=0$ the displayed inequality
precludes the hypotheses. No division in the coefficient ring is needed.

\smallskip\noindent
\emph{No old record divides the new one.}
Include $p$ as a fresh rule and write $u=\lc_Y(p)$. There are three
possibilities.
\begin{itemize}
\item If $u(E)\ne0$, the rule for $p$ works on the whole tuple of $E$.
\item If $u(E)=0$ and $u(E')\ne0$, use the induction on $k$ for the
polynomial $u$ on the trailing $k-1$ labels. The restricted arrays
still satisfy the history.
\item If both values of $u$ vanish, use the induction at the same arity
on $p-uY^\beta$. Its two evaluations have not changed.
\end{itemize}
Include both recursive lists along with $p$ before seeing the arrays.
Each step decreases the arity or, at the same arity, the leading
monomial. This gives a finite list independent of the field.
\end{proof}

\Needspace{15\baselineskip}\qheading{A cancellation with two labels.}
Take $d=1$, $y=t_{11}$ and $a=t_{22}$. Use the single old rule $q=ay-1=0$
with guard $a\ne0$, and $p=y^2-1$. Two applications of
\eqref{eq:division} give
\[
              ap-yq=y-a,\qquad a(y-a)-q=1-a^2 .
\]
At $(a,y)=(1,1)$ and $(2,1/2)$ over $\Q$ the old equation holds.
The original $p$ and the final $1-a^2$ each vanish at the first
point and are nonzero at the second. This illustrates cancellation
in Lemma~\ref{lem:division}. We assume no stability between the two points.

The polynomial $1-a^2$ is constant in $Y$, so it is its own leading
coefficient. This coefficient vanishes at the first point and survives
at the second. Recurse on the trailing label alone. Relabeling turns
$a=t_{22}$ into $t_{11}$, giving the equation $1-t_{11}^2=0$ with guard
$-1\ne0$. The rule is fresh since a two-label rule cannot embed in
one label.

\subsection{A finite tree and Ramsey extraction}\label{sec:tree}

We now assemble the tests. The order of the choices matters. We
prepare all possible continuations of a history before selecting a
homogeneous subset. We then follow one branch using that subset
throughout.

\begin{proof}[Proof of Lemma~\ref{lem:finite}]
\emph{Step 1. Prepare the tests without any input array.}
At the root the history is empty. At a node with history $\mathcal H$
use the degree
\begin{equation}\label{eq:level}
        h=h_0+\max\bigl(\{0\}\cup\{\deg q:q\in\mathcal H\}\bigr),
\end{equation}
where $q$ ranges over the equations and the degree is total degree
in \emph{all} array entries. Record the equation and guard tests of
the history and the minor tests at all sizes up to $b(d,h)$.
For each of these minors form the list of Lemma~\ref{lem:division}.
For every fresh rule on these lists, record its equation and guard,
and make a child by adjoining that rule to $\mathcal H$.

Each node has finitely many children. Along an infinite branch no
earlier leading record would divide a later one under an embedding.
This contradicts the second well-quasi-order. The tree is finite by
K\"onig's lemma. Take $\B$ to be the union of all recorded tests.
Choose $K_0\ge1$ at least as large as every segment bound $b(d,h)$,
rule arity and level $h$ in the tree. Both choices depend only on
$d,h_0$.

\smallskip\noindent
\emph{Step 2. Follow a branch on one homogeneous array.}
Fix an array $A_\circ$ on at least $K_0$ labels homogeneous for
$\B$. The invariant at the current node is that $A_\circ$ satisfies
its history. This holds at the root. At the current degree $h$,
Lemma~\ref{lem:pivot} gives a nonempty initial segment $E$ of
$A_\circ$ satisfying~\eqref{eq:equalspaces}. If every stable change
at degree $h$ preserves the equality, $E$ is adequate and we are done.

Otherwise choose an array $E'$ reached by a stable change for which
equality fails. The history holds on $E$ by restriction and also on
$E'$. Indeed, its equations have degrees at most $h$ by
\eqref{eq:level}, so their zeros persist. All guard values stay nonzero
regardless of their degrees. As in Section~\ref{sec:obstruction},
one of the recorded minors $p$ satisfies $p(E)=0$, $p(E')\ne0$.

Lemma~\ref{lem:division} supplies a fresh rule valid on some tuple of
$E$. Say it uses $k$ labels. Its equation is zero on that tuple and
its guard is nonzero on the last $k-1$ labels. Both tests were
recorded. Homogeneity applied separately at these two arities makes
the equation and the guard hold on every corresponding tuple of
$A_\circ$. Thus we can pass to the child for this rule.

The next node starts with the \emph{same} $A_\circ$ and a longer
history. The array $E'$ only witnessed a failure. We choose a new
segment at the next degree, which is allowed to differ from the
previous one. Finiteness of the tree forces this process to end with
an adequate tuple.

\smallskip\noindent
\emph{Step 3. Find such a homogeneous array in every large set.}
For each positive arity $k$ in $\B$, color a $k$-element subset,
read in increasing order, by the list of zero statuses of all tests
of that arity. At most $2^{|\B|}$ colors suffice, uniformly in the
field. The finite Ramsey theorem~\cite{Ramsey} says that for fixed
arity, number of colors and desired size there is a threshold above
which every coloring has a monochromatic subset of the desired size.
Apply it successively to the finitely many arities. Choose the size
thresholds backwards from $K_0$, then thin the input set in forward
order. A restriction preserves all homogeneities obtained earlier.
Arity zero requires no thinning. This gives $L\ge K_0$ such that
every set of at least $L$ labels contains a homogeneous set of size
$K_0$. Step~2 on this set gives the required tuple.
\end{proof}

\qheading{Returning to the algorithm.}
The first order compares positions at one degree. The second compares
leading monomials as the degree changes. Ramsey's theorem turns the
result for homogeneous arrays into a statement for all arrays.
Lemma~\ref{lem:sparse} can now shrink the support, and the grid argument
proves Theorem~\ref{thm:center}. With $h_0=1$, Proposition~\ref{prop:correct}
gives correctness over an infinite field.

\Needspace{11\baselineskip}\qheading{What depends on the fixed bound.}
The proof also describes a finite preparation procedure. Enumerate
the tree of position choices with no comparable pair to get $b(d,h)$.
Use integer polynomial arithmetic and~\eqref{eq:division} to form the
lists and explore all fresh children. Increasing injections between
finite ordered sets can be enumerated. For each Ramsey threshold test
successive sizes against all colorings until the required property
holds. The arguments above prove termination. We give no numerical
bound on this preparation as a function of $d$. The time analysis below
starts with the resulting tests and $L$ fixed. It includes computing
the input-dependent loop bounds and capacities.

\par\bigskip
\noindent{\color{rulecolor}\rule{\linewidth}{.65pt}}\par\medskip
\phantomsection
\pdfbookmark[2]{Short proofs of the two combinatorial tools}{tools}
\label{sec:tools}
\noindent{\large\bfseries\color{ink}Two combinatorial facts used in Section~\ref{sec:finite}\par}
\smallskip\noindent
The following arguments justify the forms of Higman's lemma and
the finite Ramsey theorem used above. The proof of the algorithm
continues in Section~\ref{sec:operations}.

\qheading{Higman's lemma for finite words.}
Suppose that letters are well-quasi-ordered. A word embeds in another
if its letters can be matched in order to greater or equal letters.
We show that every infinite sequence of words contains an earlier
word that embeds in a later one.

First, any infinite sequence of letters contains an infinite
nondecreasing subsequence. Some term has infinitely many later terms
above it, allowing equality. Otherwise, after choosing finitely many
terms we could skip the finitely many terms above any of them, and
continue forever without a comparable pair. Keep such a term, restrict
to the infinitely many later terms above it, and repeat.

Call a sequence of words \emph{bad} if it has no such pair.
If an infinite bad sequence exists, choose one word at a time. At each
step choose a shortest word that lets the prefix extend to an infinite
bad sequence. The sequence so obtained is itself bad, since a comparable
pair would already occur in a finite prefix. No word is empty, so
write $w_i=u_i a_i$ with last letter $a_i$. Choose
$i_1<i_2<\cdots$ with $a_{i_1}\preceq a_{i_2}\preceq\cdots$. Now form
\[
             w_1,\ldots,w_{i_1-1},\ u_{i_1},u_{i_2},\ldots .
\]
This is still bad. A prefix word embedding into $u_{i_j}$ would
embed into $w_{i_j}$. An embedding between two shortened words would
extend to their original words by matching their last letters.
But $u_{i_1}$ is shorter than $w_{i_1}$, contradicting the choice at
that step. This proves the lemma for both alphabets used above.

\qheading{Finite Ramsey theorem for subsets of one size.}
Write $R_k(t;q)$ for a sufficient size to find a set of $t$ elements
whose $k$-element subsets all have the same color, given at most $q$
colors. Assume $q\ge1$ and $t\ge k\ge1$. For $k=1$ the pigeonhole
principle gives $q(t-1)+1$.

For $k\ge2$, set $s=q(t-1)+1$. Choose a point $v_1$ and color each
$(k-1)$-element subset of the remaining set by the color obtained
on adjoining $v_1$. By induction on $k$, we can retain a large set on
which this color is constant, say $c_1$. Choose $v_2$ in the retained
set and repeat. To guarantee $s$ choices, work backwards. Set
$n_s=k-1$ and $n_{i-1}=1+R_{k-1}(n_i;q)$ for $i=s,\ldots,1$.
Starting with $n_0$ points leaves at least $n_i$ after step $i$.

Every $k$-element subset of the chosen points has color $c_i$ where
$v_i$ is its first chosen point. The other $k-1$ points were retained
at that step. At least $t$ of the $s$ points have the same $c_i$, so
they give the required set. In Section~\ref{sec:tree} a color records
exactly which tests vanish.

\section{Elementary operations and the cost of the search}\label{sec:operations}

Fix $d$ and take $h_0=1$. The tests, their formulas and the threshold
$L$ are now fixed. We first count operations in the working field.
Section~\ref{sec:heights} bounds the cost of simulating these operations
over the input field and, over $\Q$, the cost of processing individual bits.

We distinguish the number of steps in a particular execution from a
bound obtained by inspecting the program before it runs. A third
quantity, a polynomial upper bound on the latter, will sometimes
also serve to size the storage for a scalar.

\subsection{The model}

A program takes one input and returns one output. Either can be a
tuple or an array. A variable may hold a handle to a previously
computed tuple or array. Reading one component costs one step.
Constructing a table requires writing every cell. Comparing two arrays
or adding two vectors requires processing individual entries.

The scalar instructions are the constants $0,1$, negation, inversion,
the four field operations and a zero test. Each costs one step. We set
$0^{-1}=0$ and define division by multiplication by the inverse.
A machine that permits division only by nonzero elements can test for
zero and branch, at a constant factor in cost. The index instructions
use bounded counters, addition of natural numbers, truncated subtraction
$\max(a-b,0)$ and comparisons. A literal natural number $v$ costs $v+1$
steps and a literal position in a range of length $q$ costs $q+1$.
We build the integer coefficients of the fixed tests from zero and one
by addition and negation.

An address is a bounded counter, a pair of addresses or an optional
address. Its \emph{width} counts the counters, pairs and option tags
in its type. A counter has width one, a pair has the sum of the two
widths plus one, and an option has the width of its contents plus one.
Comparing two addresses visits the counters and tags recursively and
costs at most the width plus one step, including the return.
Once an address is known, one array or matrix access costs one step
and reads one scalar or handle. Thus reading $B_i[u,v]$ first retrieves
the handle to $B_i$ and then the entry at $(u,v)$.

\paragraph{How execution is charged.}
An execution returns a record consisting of a value, a step count and
a peak scalar height. The peak is the maximum height of all scalar
operands and results, including the arguments of zero tests.
The constants have height zero. We bound the initial inputs separately.
The program cannot inspect these measurements.

Sequential composition passes the value on, adds the two step counts
and takes the larger peak. A conditional executes its test, spends one
step on the branch and runs the chosen alternative. A loop with $q$
passes pays for initialization and one final check, plus the executed
body and two control steps per pass. These rules define the record by
recursion on the program and on the bounded loop lengths.

For instance, suppose the computation at address $i$ of a table of
address width $w$ returns $(y_i,t_i,h_i)$. The table returns
\begin{equation}\label{eq:tabulate}
    \left((y_i)_i,\quad 1+\sum_i(t_i+w+2),\quad
                    \max\bigl(\{0\}\cup\{h_i\}_i\bigr)\right).
\end{equation}
The $w$ steps generate the address. Two more pay for control and a
write. An empty table costs only the final check. A scan has the same
overhead and visits every address, using the success tags to retain
the first success. A reduction combines the terms in a fixed order.
It pays for initialization and, at each address, for the term, the
combination and $w+2$ steps of overhead. With no addresses it just runs
the initialization.

One can traverse a table without storing a list of addresses.
The number of addresses is fixed by the shape. For a pair multiply
the two counts, and for an option add one to the count for its contents.
Start with the first address. A bounded counter advances with a carry
when it wraps. In a pair the right component advances fastest and its
carry advances the left. An option visits the absent tag first, followed
by the possible contents. By induction on the shape, the initial
address and each successor cost at most $w$ steps if each node receives
one counter or tag update. Charging separately for increment, comparison,
branch and return gives the same order in at most $4w+3$ steps per
address. The stated index model charges $w$ and writes each cell once,
giving~\eqref{eq:tabulate}. The same traversal implements scans and
reductions. In Algorithm~1 all address widths are bounded independently
of the input dimensions.

\paragraph{A second check from the syntax.}
Let $W(p)$ denote the bound computed from the syntax of $p$.
Sequential commands add their bounds. For a conditional we include the
test, \emph{both} alternatives and one step for branching. A table or
scan with $q$ addresses of width $w$ and body bound $u$ contributes
$(q+1)(u+w+2)$. A reduction with bounds $a,b,c$ for initialization,
one term and one combination contributes $a+b+c+q(b+c+w+2)$.
A loop with bounds $a,b$ for initialization and body contributes
$a+(q+1)(b+2)$. Primitive commands use their worst-case costs.

The extra copy of each body pays for its presence in the program even
when the loop is empty. Structural induction therefore gives two bounds.
Both the number of primitive commands in the syntax and the number of
steps on any input are at most $W(p)$. The latter counts only the
instructions actually executed.

\subsection{A numerical subroutine with controlled intermediate values}

We need numerical ranks, generalized inverses and factorizations of
the coefficient matrices through a space of dimension $d$. A single
elimination procedure supplies all three. The key invariant identifies
the nonzero part of the running inverse with the inverse of a submatrix
of the \emph{original} input. This will keep the height estimate
independent of how many pivots we have already taken.

For a $p\times q$ matrix $M$, initialize $G=0$ of shape $q\times p$,
$k=0$, and zero arrays $U,V$ of shapes $p\times d,d\times q$.
In each of $q$ passes form
\[
 R=M-MGM,\qquad C=I_q-GM,\qquad E=I_p-MG.
\]
Here $C$ is local to the elimination. Scan $R$ in the prescribed order.
If $R=0$, keep the state. Otherwise take the first nonzero entry
$u=R_{ij}$ and set
\[
  G'=G+C_{:,j}\,u^{-1}E_{i,:}.
\]
If $k<d$, write $R_{:,j}$ into column $k$ of $U$ and $u^{-1}R_{i,:}$
into row $k$ of $V$, numbering slots from zero. Increment $k$.
All right-hand sides use the old state.

Let $I,J$ be the lists of the $k$ rows and columns selected so far.
We claim that each list has distinct entries, that $G$ is supported on
$J\times I$, and that rows $I$ of $MG$ and columns $J$ of $GM$ agree
with the corresponding rows and columns of the identity.
Initially the lists are empty. Since $R=EM=MC$, the claim implies that
the selected rows and columns of $R$ vanish. Both indices of the next
pivot are therefore new. Now
\[
  MG'=MG+R_{:,j}u^{-1}E_{i,:},\qquad
  G'M=GM+C_{:,j}u^{-1}R_{i,:}.
\]
The old rows and columns are unchanged. Row $i$ gains $E_{i,:}$ and
column $j$ gains $C_{:,j}$, giving the required identity entries.
The correction to $G$ is supported on
$(J\cup\{j\})\times(I\cup\{i\})$, proving the invariant.
Moreover,
$MG'M=MGM+R_{:,j}u^{-1}R_{i,:}$. Whenever a slot is available,
$UV$ gains exactly the same term.

Restricting $GM$ to $J\times J$ gives $G[J,I]M[I,J]=I_k$.
Thus $k\le\rk M$ and $G[J,I]=M[I,J]^{-1}$. At the end $R=0$.
Either an earlier scan found no pivot or all $q$ columns were selected.
Hence $M=MGM$ and $\rk M\le \rk G\le k$ by the support of $G$.
This proves the rank and generalized inverse claims. If $\rk M\le d$,
every pivot had a slot, so $UV=MGM=M$. For invertible square $M$
we have $G=M^{-1}$. The argument includes empty matrices.
If a coefficient has rank above $d$, the program still fills at most
$d$ slots and continues to evaluate the pencil using the original
coefficients.

Each pass uses a constant number of products, one scan and entrywise
array operations. A product with inner dimension $j$ needs $j$
multiplications and $j$ additions per output entry, starting at zero.
For fixed address widths the whole elimination thus uses at most a
constant times
\[
  (q+1)\bigl(1+p^2q+pq^2+p^2+q^2+pd+qd\bigr)
\]
field and index operations. This includes initialization. All temporary
values in a pass come from a fixed number of matrix products and scalar
operations applied to $M$ and the current state.

\subsection{Loops over tuples, displacements and rank trials}\label{sec:loops}

Put $S=1+r+c+m$ to allow empty dimensions. Constants in $O_d$ may
depend on the fixed tests and $L$. Since $n=md$, all matrices in a
phase have dimensions $O_d(S)$.

\begin{enumerate}[label=\textup{(\alph*)}]
\item A product of a $p\times q$ and a $q\times l$ matrix tabulates
$pl$ cells. Each summand needs two reads, a multiplication and an
addition. Including projections and loop control, the cost is
$O((pl+1)(q+1))$. We compute each operand matrix before tabulating
the product. Matrix addition, identity matrices and row scalings
require bounded work per cell. Evaluating the pencil costs
$O((rc+1)(m+1))$ by summing the scalar multiples separately at each
position. One elimination costs $O_d(S^4)$. We factor the $m$
coefficient matrices once and copy the required entries into the two
block matrices.
\item For a test of arity $k$, use $k$ nested loops over the $m$
labels. Check $i_u<i_v$ for all $u<v$. On success, evaluate the
fixed polynomial using $0,1$, single-entry reads, addition, negation
and multiplication. Count one for each nonzero result. The cost is
$O_d((m+1)^k)$ including empty ranges. At $k=0$ we visit the empty
tuple once. Summing over the tests gives $O_d(1+Q)$ for one score.
\item To enumerate the small displacements, use $L-1$ nested loops.
Each chooses either \emph{skip} or \emph{write $\gamma_j$ at $i$}.
The order is lexicographic, skip first, then label $i$, then grid
index $j$. At a leaf, start from zero and apply the commands from
right to left. Each write tabulates a vector by comparing each
coordinate with $i$. At most $L-1$ coordinates change, and every
small displacement occurs by writing its nonzero coordinates once
and filling the remaining positions with skips. Thus the scan has
\[
                         W_0=(1+mg)^{L-1}
\]
leaves, including duplicates. The work to visit the loop nodes and
construct all displacements is $O_d(SW_0)$. No vector membership
test is needed.
\item A probe forms $D_C(w)$ by row scaling and subtraction, performs
one square elimination and compares the pivot count with $n$. At full
rank it multiplies $C$ by the computed inverse. The two probes and
their scores together cost $O_d(S^4+Q+1)$ per trial. The final rank
scan evaluates and eliminates one matrix per displacement, so either
kind of scan costs at most $O_d(W_0(S^4+Q+1))$.
\end{enumerate}

In characteristic zero the direct grid uses $\gamma_j=j$ for
$0\le j<g$. To form each entry, sum the $g$ indicators $[i<j]$ in
the field. This costs $O((g+1)^2)$ for the whole grid. Each of the
$c$ phases makes $Q$ score scans and one rank scan. Including
factorization, unsuccessful scans, passes after reaching the optimum
and the final evaluation gives the direct arithmetic bound
\begin{equation}\label{eq:arithmetic}
  O_d\!\left((g+1)^2+(m+1)S^4+
         (c+1)(Q+1)W_0(S^4+Q+1)\right).
\end{equation}
By~\eqref{eq:parameters}, $Q=O_d(S^\alpha)$ and
$g=O_d(S^{\alpha+1})$. Since $L$ is fixed, $W_0$ is also polynomial
in $S$. The formal proof uses larger bounds that cover the scalar
representations below. We derive the polynomial estimates here and
identify separately the numerical constants taken from the Lean proofs.

\section{Scalar heights and the two concrete representations}\label{sec:heights}

\subsection{A single height argument for two representations}
A polynomial operation count leaves two questions. How many bits does
each intermediate fraction require over $\Q$? What does it cost to
use a large grid over a small field $K$ by working in $K(t)$?
Both questions turn on the smallest numerator and denominator needed
to represent the \emph{value} of a scalar. Simply propagating the
sizes of unreduced cross-products through every pivot can give an
exponential bound.

Take $R=\mathbb Z$ or $R=K[t]$. Say that $a\in R$ has size at most
$H$ if $|a|\le 2^H$ or $\deg a\le H$, respectively, counting zero as
having size zero. For $x\in\operatorname{Frac}(R)$ let $h(x)$ be the least
$H\ge0$ for which $x=a/b$ with $b\ne0$ and $a,b$ both of size at most $H$.
Then $h(0)=h(1)=0$, negation and inversion do not increase height, and
\[
 h(xy)\le h(x)+h(y),\qquad
 h(x\pm y)\le h(x)+h(y)+1.
\]
These follow by multiplying denominators. In particular, the sum of $r$
elements of height at most $H$ has height at most $r(H+1)$, including all
partial sums. In the grid over $K(t)$ one uses $1,t,\ldots,t^{g-1}$.
Over $\mathbb Q$ one may use $0,1,\ldots,g-1$. The height of the $i$th
grid entry in either case is at most $i$ for zero-based indexing.

Let $M$ have order $r$ and entries of height at most $H$. Choose a
representation of each entry satisfying this bound and let $D$ be the
product of the $r^2$ denominators. Each entry of $DM$ is in $R$ and has
size at most $(1+r^2)H$, by multiplying the corresponding numerator by
all denominators except its own. Each product in the determinant of $DM$
has size at most $r(1+r^2)H$. The $r!\le 2^{r^2}$ signed products increase
the size bound by at most $r^2$ on summation. Since $D^r$ has size at
most $r^3H$, we obtain
\[
 h(\det M)\le (r+1)^3(H+1),\qquad
 h\big((M^{-1})_{ij}\big)\le2(r+1)^3(H+1)
 \quad(\det M\ne0).
\]
Indeed an adjugate entry is the determinant obtained by replacing one
row by a coordinate vector. An inverse entry is the quotient of this
determinant by $\det M$. The determinant expansion
is used here only to estimate sizes. The program computes inverses by
the elimination procedure above.

\subsection{Why repeated iterations keep small scalars}\label{sec:heightloop}

Use $H_0$ to bound the heights of the input entries and $g$ to bound
the heights of the grid elements. For matrices whose entries have
heights at most $u$ and $v$, a product of inner dimension $j$ has
height at most $j(u+v+1)$ entrywise. The same bound covers the running
sums. In each of the next three loops we identify the data that carry
from one iteration to the next. This avoids iterating a polynomial
estimate a growing number of times.

\qheading{Elimination.}
When the input of a call has $q$ columns and height at most $u$,
every entry of $G$ throughout that call has height at most
$2(q+1)^3(u+1)$. Indeed $G$ is zero outside the inverse of a minor of
the original input, and the minor has order at most $q$.
Consequently $MG,GM$, the pivot residual $R$ and the operands in
the update of $G$ have polynomial height by a fixed number of
products, additions and inversions. In particular the bound on $R$
for a $p\times q$ input, forming $(MG)M$ in that order, is
\[
 \rho(u)=u+p\bigl(q(u+2(q+1)^3(u+1)+1)+u+1\bigr)+1 .
\]
Each saved factor entry has height at most $2\rho(u)$, since it is an
entry of $R$ or the quotient of two entries of $R$. Each slot is
filled at most once. This analysis includes the temporary expressions
in the update even if they have larger heights than the new $G$.

\qheading{Moving the center.}
After $i$ passes of the score search the coordinates of $z$ have
height at most $i(g+1)$. The assertion holds initially, and adding
a small displacement increases the bound by at most $g+1$. Thus
$Z_*=Q(g+1)$ bounds every $z$, including the candidates in the last
score scan. For the probes we use $D_C(z)$ and $D_C(z+y)$ with the
\emph{same} input array $C$ throughout the phase. If $C$ has height
$u$, both matrices have entries of height at most $u+Z_*+1$. Apply the preceding
elimination estimate with $q=n$, then the product estimate to
$C D_C(w)^{-1}$. The score uses fixed expression trees of bounded
size. Induction on each tree using the height inequalities bounds
every scalar subexpression by a polynomial in the input heights.
The score itself is a counter.

\qheading{Changing rank.}
In one phase a coordinate of $a$ gains at most $Z_*+g+2$ in height.
Indeed we add $z$ and a small displacement to $a$, or leave $a$
unchanged. After $i$ phases its height is at most $i(Z_*+g+2)$. Put
$X_*=c(Z_*+g+2)$. This covers also every point tested in step 2(c).
All evaluations of the pencil therefore have height at most
\[
                       H_0+m(X_*+H_0+1)+1 .
\]
The same original coefficients are used in all phases. The factor
matrices depend only on these coefficients. Computing $G$ for $M(a)$
and multiplying to form $-V(GU)$ now gives a polynomial height bound
for every phase's original $C$. This closes the estimates for all
three loops. A failed trial contributes to the peak height but never
supplies an inverse or a matrix of coefficients to the next trial.

\subsection{Working over an arbitrary field}\label{sec:auxiliary}

For any injective field map $K\to\F$, the induced map on polynomial
rings in the $m$ variables is injective, as is seen on coefficients.
The map commutes with determinants. It therefore preserves the
nonvanishing of each minor in~\eqref{eq:pencil}, and so preserves
$\crk M$. It also preserves all numerical coefficient ranks. In
particular, whatever the characteristic or cardinality of $K$, take
$\F=K(t)$, with $t$ a new indeterminate. The list
$1,t,\ldots,t^{g-1}$ has $g$ distinct elements since their degrees
differ. Here the embedded input has $H_0=0$.

\qheading{Representing the extension.}
Store a scalar of $K(t)$ in two arrays of $J+1$ coefficients,
in increasing order of powers. Require the polynomials $a,b$ represented
by these arrays to be coprime, with $b\ne0$. This is a representation
invariant. If $a/b=c/e$, $e\ne0$ and $\deg c,\deg e\le J$, then
$ae=bc$ and coprimality gives $a\mid c$ and $b\mid e$. Thus a
reduced pair fits the same capacity. If $c=0$ then $a=0$ and $b$
is a unit.

For addition and multiplication, form the ordinary cross-products at
capacity $2J$. Compute a gcd, divide both polynomials by it, and resize
to $J$. The preceding observation justifies the last step whenever
the output height is at most $J$. Negation negates each numerator
coefficient. A zero test scans the numerator. Inversion returns
$0/1$ for zero and interchanges the two arrays otherwise.

We give the operation count for dense arrays. In degree capacity $D$,
compute the coefficient of degree $k$ of a product by visiting all pairs
$i,j$ and retaining the terms with $i+j=k$. This gives $O((D+1)^3)$
operations for all output cells. To find the degree, count the thresholds
$k=1,\ldots,D+1$ for which a coefficient of index at least $k$ is
nonzero. The cost is $O((D+1)^2)$. Test the zero polynomial separately,
since the count is zero also for a nonzero constant.

Long division by a nonzero polynomial uses $D+1$ passes. If the
remainder is nonzero and has sufficient degree, one monomial of the
quotient cancels its leading term. The product being subtracted fits
the array because its degree equals that of the old remainder. The
degree drops or the remainder vanishes, so the allotted passes suffice.
Each pass needs at most a constant number of convolutions and degree
computations. Thus division costs $O((D+1)^4)$.
The successive nonzero divisors in Euclid's algorithm have strictly
decreasing degrees. At most $D+1$ divisions therefore suffice, for
a total cost of $O((D+1)^5)$. All unused passes keep the state unchanged.
The two divisions by the resulting gcd are exact, and the B\'ezout
identity proves that the reduced pair is coprime.

With $D=2J$, this proves a polynomial bound for each scalar instruction.
The Lean cost estimates allow $4096(D+2)^4$ for a
division, $16384(D+2)^5$ for a gcd and $70000(D+2)^5$ for reduction
including resizing. The common upper bound, including cross-products,
index operations, array accesses and repeated local computations, is
$100000(2J+2)^5$ base operations per instruction. Only the order of
growth is needed below.

Choose a common polynomial bound $b$ on the work and the peak height
of the search on the embedded coefficients and the specified grid.
Take $J=b+g$, which covers the input, the grid and every result.
The input program fills the coefficient arrays of
each constant by testing the degree index against zero. It fills
those of $t^j$ by testing against $j$, and supplies denominator one.
It makes these arrays for all $(m+1)rc$ input entries and all $g$
grid elements. Including empty shapes, this takes at most
\[
       O\bigl(((m+1)(rc+1)+g+1)(J+1)\bigr)
\]
operations for direct tabulation. The formal proof uses the larger
scalar simulation bound in place of $J+1$ here as well.
The remaining program costs at most $b\cdot 100000(2J+2)^5$.
Indeed, induction on the construction of the search replaces each
scalar operation by its implementation. Related operands produce
related results, a zero test selects the same branch, and tables and
loops preserve the representation one cell or iteration at a time.
The simulation factor is at least one so it also covers the unmodified
index and control instructions. This proves the claim over $K$ using
only $K$ for scalar arithmetic.

\subsection{Rational bit bounds and a program on binary words}\label{sec:bits}

Count the bits of a reduced fraction $a/v$ with $v>0$ as
$1+\size(|a|)+\size(v)$, with $\size(0)=0$ and
$\size(n)=1+\lfloor\log_2 n\rfloor$ for $n>0$.
Let $H$ bound this number for every entry. Then $H_0=H$ is a valid
initial height bound. Use the direct grid of integers in
Section~\ref{sec:loops}. Let $b$ be the work and height allowance
for this computation, including the grid construction. By the
preceding estimates it is
polynomially bounded in $N+H$. Set $J=H+b$.

The direct program needs no input bound $H$. Its instructions are
the same for all bounds used to certify it. Changing the function
that measures height preserves the computed value and step count,
by induction on the syntax. In particular, we can bound the time in
terms of $N$ alone by assigning height zero to every scalar, then
use the genuine height to bound bit lengths on \emph{the same run}.

For a reduced fraction $x=a/v$ with $v>0$, the inequality $h(x)\le J$
is equivalent to $|a|,v\le 2^J$. Indeed, every representing pair
with nonzero denominator is a nonzero integral multiple of $(a,v)$.
The two magnitudes and the sign bit together take at most $2J+3$
bits. Even before reduction, each cross-product from a binary operation
on such inputs has magnitude at most $2^{2J}$, and a sum or difference
of two products has magnitude at most $2^{2J+1}$. Each resulting integer
therefore has at most $k=2J+2$ magnitude bits.

In the Euclidean computation on the absolute values, use the transition
$(a,b)\mapsto (b\bmod a,a)$ when $a>0$ and leave $(0,b)$ unchanged.
No operand grows beyond $k$ bits. Two transitions at least halve the first
argument. Indeed for $r=b\bmod a>0$ the next remainder $a\bmod r$ is
less than $r$ and at most $a-r$, and $r=0$ already gives a terminal state.
Thus $2k$ transitions suffice. Together with ordinary binary multiplication
and division, these estimates give polynomial bit cost for each rational
instruction when $J$ is polynomially bounded. A formal
cross-product for division by zero could give a zero denominator.
The circuit tests for zero before taking the reciprocal and uses the
totalized value zero in that case.

\paragraph{Charging individual bits.}
We now replace each rational instruction by a Boolean
circuit. A word is a sequence of bits, least significant first, with a known
length. The circuit may form a pair of handles, project either component,
emit one bit, branch on one bit, or compose two circuits. A projection
from a nested word is charged at every level. The definition of the
circuit language excludes arithmetic on integers, including conversion of
a whole word to an integer. The mathematical value of a word is used only
in the proof.

At capacity $J$ each fraction uses two signed words, each with
$k=2J+2$ magnitude bits. The magnitudes equal the reduced numerator and
denominator magnitudes, and the quotient of the signed words is the
intended value. Allowing a negative denominator makes reciprocal a swap
after a zero test. For an addition, first multiply across, then add the
signed products by either a carry chain or a borrow chain, depending on
the signs. Normalize by dividing both magnitudes by their gcd while
retaining the two signs. This preserves the quotient and restores
the representation invariant. A zero numerator poses no problem as
the nonzero denominator is divided by its entire magnitude.

A chain of $k$ full adders or subtractors has linear cost. For
multiplication, scan the multiplier from its high end and update a
partial product $p$ to $2p+ba$, where $b$ is the incoming bit and $a$
the multiplicand. Nonnegative partial products never exceed the final
product. For division by a positive integer $v$, scan the dividend from its
high end. Given a remainder $r<v$, form $u=2r+b$. Since $u<2v$,
the borrow in $u-v$ determines whether to keep $u$ or $u-v$.
The complement of the borrow is the quotient bit. The value of $u$
is bounded by the current dividend prefix,
so all operations fit in the same width. Each scan has $k$ stages with
linear cost per stage, including recomputation of local expressions.
In both scans the result of the recursive call is stored once
before projecting its components. Consequently a
multiplication or division takes $O((k+1)^2)$ steps. The $2k$
Euclidean passes and two exact divisions take $O((k+1)^3)$.

For comparison with the implementation, the Lean bounds for one
$k$-bit unsigned multiplication or division, a gcd and normalization
of a pair are respectively $2000(k+1)^2$, $7000(k+1)^3$ and
$15000(k+1)^3$. Including sign handling, cross-products and control,
the common bound is $10^6(2J+3)^3$ elementary operations per rational
instruction. The outer algorithm retains the stated unit costs for
indices and single array accesses.

\qheading{Reading the input.}
The input cell consists of a sign and two $H$-bit magnitude words
encoding the reduced numerator and positive denominator. The circuit
copies the words and pads them to the working width $k$, adding a
positive sign for the denominator. This takes at most $2(5k+1)+12$
steps per cell, since a single recursive copy takes at most five
steps per output bit and a final step. Thus the cost, including loops
over all the input cells, is bounded by
\[
    O\bigl((m+1)(rc+1)(k+1)\bigr)+b\cdot 10^6(2J+3)^3 .
\]
The same induction on the program as in Section~\ref{sec:auxiliary}
proves that the returned rank agrees with the direct run. For these
two programs agreement holds even on inputs exceeding the promised
coefficient ranks. The compiled binary program contains no field
operations, including in branches never taken.

\Needspace{10\baselineskip}
\subsection{Combining the bounds}
\paragraph{Addresses and counters.}
Suppose all natural counters in the input of a subprogram have at most
$b_0$ bits. This includes counters nested inside pairs, options and table
entries. We treat scalars separately. If the subprogram takes $t$ steps,
every counter it uses or returns, including every component counter of
an address, has at most $b_0+t$ bits.

This follows by induction on the construction of the program. Initializing
a literal $a$ costs $a+1$ steps. Addition increases the maximum operand
length by at most one, and truncated subtraction never increases it.
Sequential composition adds the allowances of its two parts. For a loop
enumerating $q$ addresses, every component counter of an address
is less than $q$ whenever present. Reserve one unit of loop overhead
per address for these counters. In a right fold, for example, a suffix
of length $j$ and cost $t_j$ needs at most $b_0+q+t_j-j$ bits,
by induction on $j$. The overhead for each new address pays for the
unit lost on replacing $j$ by $j+1$. At $j=q$ this gives the required
bound. The same argument covers scans and table construction.
The matrix input cells contain only scalars or bits, so initially we
may take $b_0=0$. Thus arithmetic time also bounds counter lengths.

In particular the only natural arithmetic used on data is addition
and truncated subtraction. It serves to count nonzero observations or
nonzero entries, advance pivots, and calculate buffer indices and
degrees. There is no instruction to pack a vector into a counter,
extract an arbitrary digit of a counter, or convert a field element
to an integer.

\paragraph{Computing the loop bounds and capacities.}
The program receives the dimensions along with access to the
coefficient arrays. Before it reads a matrix entry, a preliminary
calculation produces $(Q,g,J)$. The first two entries are given
by~\eqref{eq:parameters}. In the general-field computation,
$J=b+g$ uses the bound $b$ of Section~\ref{sec:auxiliary}.
The direct rational version can use this same calculation and
ignore the third result. In the binary version, $J=H+b$ uses
the direct allowance of Section~\ref{sec:bits}.

Here is why a fixed expression suffices for each of these quantities.
The allowable leaves are the dimensions $r,c,m$, the binary input
width when present, and fixed nonnegative integers. Addition and
multiplication form the expression trees. A coordinate read costs
one, a constant $v$ costs $v+1$, and a sum costs one after both
operands have been evaluated. To form $ab$ add $b$ to zero $a$
times. This costs $2+3a$ after evaluating the operands, by the
bounded-loop rule. Two more steps assemble the triple.

For each expression let $u$ be its number of steps plus the
largest natural value seen in that computation, including its
answer. Each leaf has $u$ bounded by a polynomial in the total
input dimension, with $H$ added in the binary case. Given bounds
$p,q\in\N[X]$ for the two children, $p+q+1$ suffices for their sum
and $4p+q+2+pq$ for their product. To check the latter, all partial
sums are at most $ab\le pq$ and the additional time is at most
$2+3p$. Fixed powers follow by repeated multiplication. In particular
a fixed tree has a polynomial time bound and a polynomial bound on
the \emph{values} of all its counters.

The work and height bounds used to size the computation have precisely
this form. Table and loop rules use sums and products, the inverse
bound uses a cube, and each simulation uses a fixed power. If several
bounds must hold simultaneously we can add them. Recursions on test
formulas, tuple lengths and the depth of the sparse search unfold
to fixed depths depending only on $d$. Thus, at each step of the
proof of a polynomial upper bound, we can also construct an expression
computing the chosen allowance. All constants and tests are fixed
before the field and dimensions are given.

\Needspace{15\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $d$ and apply Lemma~\ref{lem:finite} with $h_0=1$. Fix the resulting
test list, its formulas and a support threshold $L$ once and for all.
By Theorem~\ref{thm:center} and Proposition~\ref{prop:correct} the
search over an infinite field returns the required rank on each
promised input. Section~\ref{sec:auxiliary} transfers this conclusion
to every input field. Section~\ref{sec:bits} gives the direct and
binary versions over $\Q$. Each program terminates on every input of
its shape, by the bounded loops and total operations of the interpreter.

Include the preliminary computation of $Q,g$ and the capacities.
For $K(t)$, the embedded input has height zero, so the cost of the
simulation is polynomial in $N$. Measuring every height as zero gives
the same conclusion for the step count of the direct rational program.
Add polynomial bounds for these two costs and for the preliminary
computation on $r,c,m$ to obtain $T_d$.

Over $\Q$ with $H_0=H$, the bound $b$ of Section~\ref{sec:bits} is
polynomial in $N+H$. Add polynomial bounds for $2(H+b)+3$, for the
binary computation including input padding, and for the preliminary
computation on $r,c,m,H$ to obtain $P_d$. All these bounds hold
without the rank hypothesis. That hypothesis enters the proof of
correctness.
\end{proof}

\section{The formal statement}\label{sec:lean}

The main theorem of the Lean 4 formalization is in \lean{Main.lean}.
The variable count $m$ is called \lean{n} there, and \lean{D}
denotes the family of variable coefficients. The order of the
quantifiers matters. For each $d$ the theorem supplies finite test
data, $L$, two polynomials, a pair of preliminary programs and three
program families. Equalities identify the families with the constructions
above. The field and the dimensions select the relevant arithmetic
program. The binary family also takes an input word width. In every
case the program syntax is fixed before the matrix entries are supplied.

The interpreter is a total function, so an input determines a unique
execution record. The answer, the number of steps and the peak scalar
height come from that single record. The rank hypothesis is used for
correctness. The step and counter bounds hold independently, and the
time inequalities include the actual preliminary steps.

For the direct rational program, the bound $H$ is quantified
\emph{after} the run has been fixed. For every valid $H$ the conclusion
covers reduced fractions and unreduced calculations, and gives a unique
binary execution returning the same answer. The theorem also bounds
work directly from the syntax and proves that the binary program
contains no field instructions.

\begin{center}
\small
\begin{tabular}{@{}p{.485\linewidth}p{.47\linewidth}@{}}
\toprule
Proof component & Selected Lean files\\
\midrule
Rank increase and translation & \lean{BDRaise}, \lean{BDShift}\\
Local witnesses and persistence & \lean{BDReduction}, \lean{BDStage}, \lean{OI}\\
Search and rank phases & \lean{WSJourney}, \lean{Algorithm}\\
Loop bounds and capacities & \lean{ModelPoly}, \lean{AlgorithmPlan}\\
Execution, traversal and work & \lean{ModelMachine}, \lean{ModelEnum}, \lean{ModelWork}\\
Elimination and its cost & \lean{LASolve}, \lean{LASize}, \lean{LACost}\\
Base-field simulation & \lean{SCSim}, \lean{SCBackend}, \lean{AlgorithmField}\\
Rational and bit computations & \lean{AlgorithmRational}, \lean{BinaryRank}\\
\bottomrule
\end{tabular}
\end{center}

The constants for the two scalar simulations are recorded in
\lean{SCArithmetic}, \lean{SCSim} and in \lean{SCNatCost},
\lean{SCWordCost}, \lean{SCBinaryCost}, respectively.
The specifications use rank, determinants and polynomial evaluation.
The programs compute ranks by elimination and evaluate the fixed
tests with the instructions of Section~\ref{sec:operations}. Only zero and one are
available as scalar constants.

\qheading{Version of the formalization.}
The main theorem and the declarations in the table are unchanged from
\href{https://github.com/tomabou/math/tree/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank}{\lean{tomabou/math} at commit \lean{9325268728b2}},
directory \lean{edmonds-coefficient-rank}, using Lean and mathlib
4.28.0. The main result is
\href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/Main.lean\#L59-L77}{\lean{BoundedRank.fixed\_coefficient\_rank}}.

\newpage
\phantomsection
\pdfbookmark[2]{Where the common center proof enters the formal argument}{leanmap}
\subsection*{Where the common center proof enters the formal argument}
\label{sec:correspondence}
The formal proof uses a linear functional on $(1,\vecc R)^{\otimes h}$
to represent an objective of degree at most $h$. The constant slot
supplies the padding for lower degrees. The table follows the logical
dependencies from the local criterion to a rank increase. Each name
links to the indicated declaration.

\smallskip\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Mathematical step} & \textbf{Lean declarations}\\
\midrule
Response and translation & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDResp.lean\#L96}{\lean{resp}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDShift.lean\#L46}{\lean{Reg.translate}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDShift.lean\#L59}{\lean{change\_add}}\\[2pt]
Objectives and columns & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDFits.lean\#L18}{\lean{Fits}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDCoeff.lean\#L77}{\lean{column\_iff}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDCoeff.lean\#L104}{\lean{proper\_hit}}\\[2pt]
The two spaces & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDMatrixProfile.lean\#L173}{\lean{matrixDone\_eq}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDEmbed.lean\#L140}{\lean{proper\_substitution}}\\[2pt]
Pivots at fixed degree & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/OI.lean\#L189}{\lean{OI.pivot\_wqo}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDProfile.lean\#L75}{\lean{homogeneous\_stop}}\\[2pt]
Leading monomials & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/OI.lean\#L122}{\lean{OI.star\_wqo}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/OI.lean\#L383}{\lean{OI.rule\_restart\_wf}}\\[2pt]
Cancellation and new rules & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDCancel.lean\#L99}{\lean{cancelAt\_eval}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDDivide.lean\#L52}{\lean{offer\_star}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDDivide.lean\#L105}{\lean{offer}}\\[2pt]
Persistence and extraction & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDStage.lean\#L44}{\lean{stage}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/OIRamsey.lean\#L205}{\lean{OI.finiteRamsey}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDCollection.lean\#L45}{\lean{collection}}\\[2pt]
Finite observations & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDReduction.lean\#L125}{\lean{cover\_exists}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDProfile.lean\#L37}{\lean{Stable}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDProfile.lean\#L44}{\lean{Adequate}}\\[2pt]
Smaller support & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDDescent.lean\#L48}{\lean{descent}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDReduction.lean\#L93}{\lean{shrink\_alive}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDReduction.lean\#L128}{\lean{small\_alive}}\\[2pt]
Grid and common center & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDLines.lean\#L136}{\lean{Along.grid}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDSearch.lean\#L58}{\lean{Saturated.hits}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDSearch.lean\#L79}{\lean{Journey.hits}}\\[2pt]
Rank increase & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDPivot.lean\#L133}{\lean{Update.rank\_test}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDRaise.lean\#L97}{\lean{Update.improve\_iff}}\\[2pt]
The two scans & \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/WSJourney.lean\#L81}{\lean{WS.saturate\_ok}}, \href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/Algorithm.lean\#L167}{\lean{Algorithm.answer\_correct}}\\[2pt]
\bottomrule
\end{tabularx}

\qheading{Why the definitions suffice.}
In Section~\ref{sec:descent}, adequacy asks for $\mathcal L_h$ after
every stable change. The formal definition
\href{https://github.com/tomabou/math/blob/9325268728b256f685cb7a8e74f48358892503de/edmonds-coefficient-rank/BDProfile.lean\#L37-L45}{\lean{Adequate}} requires
\lean{Done} after every such change. For the coefficient matrices,
\lean{Done} means that every pivot of $U_h$ occurs in $P_h$.
The inclusion $P_h\subseteq U_h$ then gives~\eqref{eq:equalspaces}.
Section~\ref{sec:spaces} supplies the implication to $\mathcal L_h$.
The formal proof feeds this stronger criterion directly into the
support argument. In particular the proof needs no decision procedure
for adequacy.

\qheading{How the finite tree is expressed.}
Section~\ref{sec:tree} takes a union over a finite tree. In the
formalization, \lean{stage} uses well-founded induction on extensions
of the history by a fresh rule. At each step the finitely many
requirements hold simultaneously for a sufficiently large size bound
and a sufficiently inclusive finite test set. The proof obtains the
existence of fixed data. The search time in Theorem~\ref{thm:main}
includes the plan using those data to size the loops and scalar
representations on a given input.

\qheading{A direct check of the three-label example.}
The \href{https://github.com/tomabou/math/tree/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/edmonds-coefficient-rank}{project directory} also contains \lean{ReadingExamples.lean}.
This module checks the examples in Sections~\ref{sec:descent} and~\ref{sec:finite}. For instance, take
$E=C^{e_2}$ from Section~\ref{sec:spaces} and write
$R(u,v,w)=R_E((u,v,w)^{\mathsf T})$. Only the entry $(3,1)$ has a
term involving both $u$ and $w$, namely $(1+v)uw$. Taking differences
in the two end variables gives
\[
\begin{aligned}
 &R(u,v,w)-R(u,v,0)-R(0,v,w)+R(0,v,0)\\
 &\quad=(1+v)\bigl(R(u,0,w)-R(u,0,0)-R(0,0,w)+R(0,0,0)\bigr).
\end{aligned}
\]
The constants cancel on each side, so replacing every $R$ by $f(R)$
preserves this identity for any affine $f$. Every term except the
first uses a point with at least one zero coordinate. If $f(R)$
vanishes at all such points, it vanishes everywhere. This proves
$\mathcal L_1(E)$ directly. The corresponding declarations are
\lean{planes\_identity} and \lean{after\_move}. The proof of the main theorem is independent of this module.

\qheading{Reproducing the checks.}
From \lean{edmonds-coefficient-rank}, run
\href{https://github.com/tomabou/math/blob/a9c74f3ff31b340994f0bbb70b8bc4939671ff82/edmonds-coefficient-rank/scripts/verify.sh}{\lean{bash scripts/verify.sh -{}-cache}}.
The script builds the project, audits the axiom dependencies and
declaration names, and replays the local modules in the Lean kernel.
Add \lean{-{}-fresh} to replay \lean{Main} and its imports from an empty
environment.

\section{How the coefficient rank affects the running time}\label{sec:exponent}

For each fixed $d$, the algorithm uses a fixed list of tests and a fixed
support threshold. These choices determine the degree of the polynomial
time bound in two ways.

\qheading{Counting observations.}
Write $\alpha=\alpha(d)$ for the maximum arity of a test. A single
test of arity $k$ gives $\binom{m}{k}$ observations, one for each
increasing tuple of labels. The implementation visits $m^k$ tuples
and checks their order. The same dependence appears in the number
$Q=|\B|(m+1)^\alpha$ of passes allowed for the score to rise.
Reducing the cost per test alone leaves both counts unchanged.

\qheading{Finding a displacement.}
Theorem~\ref{thm:center} bounds the number of coordinates that have
to change from the chosen center. It does not specify their labels.
The strict limit of fewer than $L=L(d)$ changed coordinates applies
to the move from the center. Reaching that center can already involve
many coordinates, as in Section~\ref{sec:idea}. This is why the search
of Section~\ref{sec:loops} visits $(1+mg)^{L-1}$ command sequences
per scan. The grid size $g$ also depends on
the number of observations. Writing $S=1+N$, we obtain from
\eqref{eq:parameters}
\[
 Q=O_d(S^\alpha),\qquad g=O_d(S^{\alpha+1}),\qquad
 W_0=O_d\bigl(S^{(\alpha+2)(L-1)}\bigr).
\]
Both $\alpha$ and $L$ thus enter the exponent of the direct arithmetic
bound~\eqref{eq:arithmetic}. These are upper bounds for the stated
algorithm. They give no lower bound for Edmonds' problem.

\qheading{How many trials are needed?}
Fix a phase of Algorithm~1 on an input with $\rk B_i\le d$ for all $i$.
Work over the infinite field of that phase.
For regular $x$, put $v(x)=(1,\vecc R_C(x))$. Let $z$ be a regular
center at which no small displacement preserving regularity can increase
the score for the tests and grid of that phase. Theorem~\ref{thm:center} with $h_0=1$ gives
\[
 \operatorname{span}\{v(z+y):y\text{ small},\ z+y\text{ regular}\}
 =
 \operatorname{span}\{v(x):x\text{ regular}\}.
\]
Indeed, if the first space were smaller, a linear functional vanishing
on it would detect some $v(x)$ on the right. This would contradict
the theorem for the corresponding affine polynomial in the entries
of the response. A basis selected from the left therefore uses at
most $1+(md)^2$ trials, the dimension of the ambient space. By Lemma~\ref{lem:rank}, one of these trials
witnesses a rank increase whenever an increase is possible.

\qheading{Can we find these trials efficiently?}
A direct construction of such a spanning family could bypass the
score search. The points may depend on the input. They need only be
regular and span the indicated space. Extracting a basis after the
full enumeration would save no time in generating the candidates.

A further question is whether a single algorithm can solve the problem
in time $f(d)S^p$ for a computable function $f$ and a constant $p$
independent of $d$~\cite{DF}. Such a bound would have to cover the
construction of any auxiliary data from $d$. For the scalar simulations
it would also require bounds on scalar sizes with exponents independent
of $d$.

\paragraph{Use of AI.}
OpenAI Codex was used to develop the Lean proofs, draft and revise
the manuscript from the supplied mathematical argument, check references,
prepare the Japanese translation and formalize the additional examples.
In this revision OpenAI Codex helped align the abstract with the support
threshold, compare related results and document the verification steps.
The Lean proof covers the theorem specified in Section~\ref{sec:lean}.
The span argument in this section has not been formalized.

\clearpage
\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}